\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage[section]{placeins}
\usepackage{float}
\usepackage{framed}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Explicit Non-Asymptotic Two-Sided Bounds for Pickands' Constants via Gaussian Comparison, Parabolic Airy Suprema, and Hunter-Worsley Inequalities},
  pdfauthor={Adrien Portier}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]

\numberwithin{equation}{section}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Ai}{Ai}
\DeclareMathOperator{\RePart}{Re}

\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}

\title{Explicit Non-Asymptotic Two-Sided Bounds for Pickands' Constants via Gaussian Comparison, Parabolic Airy Suprema, and Hunter--Worsley Inequalities}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}}
\date{December 2026}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}
\providecommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}
\providecommand{\ocinterval}[2]{\mathopen{]}#1,#2\mathclose{]}}
\providecommand{\cointerval}[2]{\mathopen{[}#1,#2\mathclose{[}}

\begin{document}

\maketitle

\begin{abstract}
The Pickands constant $\cH_\alpha$, $0 < \alpha \le 2$, is the exact leading coefficient in the high-level excursion probability $\PP(\sup_{t \in [0,T]} G(t) > u) \sim \cH_\alpha T u^{2/\alpha}\bar\Phi(u)$ of a stationary Gaussian process with correlation $1 - |t|^\alpha + o(|t|^\alpha)$ near the origin, and governs overflow asymptotics in Gaussian fluid queues. Its exact value is known only for $\alpha = 1$ and $\alpha = 2$. We prove explicit non-asymptotic lower and upper bounds for $1 \le \alpha \le 2$ (and refined upper bounds on $\ocinterval{0}{1}$). They show that $\cH_\alpha > 1/\Gamma(1/\alpha)$ for every $\alpha \in \cointerval{1.76}{2}$, disproving a classical conjecture on an explicit interval, and for $0 < \varepsilon \le 0.03$ they give
\[
1 + \tfrac\varepsilon4\log\tfrac1\varepsilon - 0.38\,\varepsilon\ \le\ \sqrt\pi\,\cH_{2-\varepsilon}\ \le\ 1 + \tfrac\varepsilon4\log\tfrac1\varepsilon + 0.72\,\varepsilon.
\]
Across the twenty exponents in $\oointerval{1}{2}$ that we evaluate in outward-rounded ball arithmetic, the certified ratio of the upper to the lower bound is at most $1.49$ ($1.36$ at $\alpha = 1.5$, $1.054$ at $\alpha = 1.9$, $1.002$ at $\alpha = 1.998$), compared with factors of $5$ to $19$ for the earlier analytical bounds of Table~\ref{tab:comparison-12}. These enclosures transfer directly to certified multiplicative intervals for stationary Gaussian tail coefficients, finite-horizon Wills functionals, and Piterbarg constants.

For the upper bound, we compare fractional Brownian motion with a Brownian motion plus an independent random slope, and express the constant of this process through a one-dimensional Airy integral alongside integral-free elementary bounds. For the lower bound, we write the discrete Pickands constant in terms of record increments and apply Hunter--Worsley inequalities with one or two predecessors, complemented near $\alpha = 1$ by a Slepian comparison with a time-changed Brownian motion plus a random slope that is exact at both $\alpha = 1$ and $\alpha = 2$. We also interpolate the lattice by independent Brownian bridges to obtain a constant bracketing $\cH_\alpha$ from above for $\alpha \ge 1$ and from below for $\alpha \le 1$, enabling exact two-sided Monte Carlo estimation with known discretization sign.
\end{abstract}



\section{Introduction}

\subsection{Definitions and probabilistic consequences}\label{subsec:definitions}

Let $B_\alpha = (B_\alpha(t))_{t \in \R}$ be a two-sided standard fractional Brownian motion with Hurst index $H = \alpha/2 \in \ocinterval{0}{1}$, i.e., a centered continuous Gaussian process with $B_\alpha(0) = 0$ and $\Cov(B_\alpha(s), B_\alpha(t)) = \frac{1}{2}(|s|^\alpha + |t|^\alpha - |t - s|^\alpha)$, so $\EE[(B_\alpha(t) - B_\alpha(s))^2] = |t - s|^\alpha$. Set $X_\alpha(t) \triangleq \sqrt{2}\,B_\alpha(t) - |t|^\alpha$ (so $\EE[e^{X_\alpha(t)}] = 1$).

\begin{definition}[Pickands, Wills, and discrete Pickands constants]\label{def:pickands-constants}
For $\alpha \in \ocinterval{0}{2}$, $T > 0$, and $\delta > 0$, define the \emph{finite-horizon Pickands constant} (or \emph{Wills functional} \cite{Vitale1996}), the \emph{Pickands constant}, and the \emph{discrete Pickands constant} by
\begin{equation}\label{eq:def-H}
\cH_\alpha(T) \triangleq \EE\!\left[\sup_{t \in [0, T]} e^{X_\alpha(t)}\right], \qquad
\cH_\alpha \triangleq \lim_{T \to \infty} \frac{\cH_\alpha(T)}{T}, \qquad
\cH_\alpha^\delta \triangleq \lim_{T \to \infty} \frac{1}{T}\,\EE\!\left[\sup_{t \in [0, T] \cap \delta\Z} e^{X_\alpha(t)}\right].
\end{equation}
For any centered continuous Gaussian process $U$ with stationary increments and $U(0) = 0$, $\cH_U(T)$, $\cH_U$, and $\cH_U^\delta$ are defined analogously with $\sqrt{2}\,U(t) - \Var(U(t))$ in place of $X_\alpha(t)$ \cite{Debicki2006, DebickiEngelkeHashorva2017}.
\end{definition}

If $(G(t))_{t \ge 0}$ is a centered stationary Gaussian process with unit variance and correlation $r(t) = 1 - a|t|^\alpha + o(|t|^\alpha)$ as $t \to 0$ (with $r(t) < 1$ on $\ocinterval{0}{T}$), then Pickands' theorem \cite{Pickands1969a, Pickands1969b, Berman1992, Piterbarg1996} yields
\begin{equation}\label{eq:tail}
\PP\!\left(\sup_{0 \le t \le T} G(t) > u\right) \sim \cH_\alpha\,T\,a^{1/\alpha}\,u^{2/\alpha}\,\bar{\Phi}(u) \qquad \text{as } u \to \infty,
\end{equation}
where $\phi$, $\Phi$, and $\bar{\Phi} \triangleq 1 - \Phi$ denote the standard normal density, CDF, and tail. Beyond \eqref{eq:tail}, $\cH_\alpha$ governs overflow asymptotics in Gaussian fluid queues, ruin probabilities \cite{HuslerPiterbarg1999, DebickiMandjes2011}, change-point critical values \cite{Bai2022}, and extremal indices of Brown--Resnick processes \cite{DebickiEngelkeHashorva2017, DebickiHashorva2020}. Any certified enclosure $[L, U]$ for $\cH_\alpha$ places the asymptotic tail prefactor in $[L, U]\,T a^{1/\alpha} u^{2/\alpha}\bar\Phi(u)$ with certified multiplicative uncertainty $U/L$ and no statistical or discretization error, and transfers directly to Piterbarg constants via \eqref{eq:piterbarg-transfer}.

\emph{Values of $\alpha$ in applications.} The index $\alpha$ measures the local regularity of the process, and Table~\ref{tab:applications} gives the ratio $U/L$ for four typical values. By \eqref{eq:tail}, a factor $U/L$ on the probability amounts to an uncertainty of about $u^{-1}\log(U/L)$ on the level $u$ that is exceeded with a given small probability. At all exponents of Table~\ref{tab:known-values} in $[1, 2]$, this uncertainty is at most $0.4/u$. For rough processes, with $\alpha$ near $0.2$, it is about $18.5/u$, and the bounds only control the order of magnitude of $\log\cH_\alpha$. All these statements concern the equivalent as $u \to \infty$. They give no error bound for the probability at a fixed level $u$.

\begin{table}[!ht]
\centering\small
\caption{Ratio $U/L$ of the best upper to the best lower bound on $\cH_\alpha$ for typical local regularities. The earlier bounds are those of Section~\ref{subsec:values}.}
\label{tab:applications}
\begin{tabular}{@{}llll@{}}
\toprule
$\alpha$ & Example & Earlier $U/L$ & $U/L$ here \\
\midrule
$2$ & processes with mean-square differentiable paths & $1$ (exact) & $1$ (exact) \\
$1.5$ & fluid queue with fractional Brownian input, $H = 0.75$ \cite{HuslerPiterbarg1999} & $15.6$ & $1.36$ \\
$1$ & Ornstein--Uhlenbeck process, $r(t) = e^{-|t|}$ & $1$ (exact) & $1$ (exact) \\
$0.2$ & rough log-volatility, $H$ of order $0.1$ \cite{GatheralJaissonRosenbaum2018} & $6.8 \cdot 10^{8}$ & $1.1 \cdot 10^{8}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Known values, earlier bounds, and the gamma conjecture}\label{subsec:values}

Exact values are known only at $\cH_1 = 1$ (Brownian motion) and $\cH_2 = 1/\sqrt{\pi} \approx 0.56419$ ($B_2(t) = t Z_0$). Monte Carlo estimates were reported by Dieker and Yakir \cite{DiekerYakir2014} ($0.7 \le \alpha < 2$, with error bounds unusable below $\alpha = 1$) and Choi \cite{Choi2015}; discretization and truncation bias are difficult to control rigorously (e.g., Choi's estimate $0.9834 \pm 0.0007$ at $\alpha = 1$ lies over $20$ standard errors below $\cH_1 = 1$, and his estimate $0.5718$ at $\alpha = 1.998$ is ruled out by our certified upper bound $0.5668$). The conjectured identity $\cH_\alpha = 1/\Gamma(1/\alpha)$ (which matches $\alpha = 1, 2$ and the first-order slope $-\gamma_{\mathrm{E}}$ at $\alpha = 1$ \cite{DelormeRossoWiese2017}) was disproved for small $\alpha$ by Harper \cite{Harper2017} (with an inexplicit constant $c_{\mathrm{H}}$) and in a left neighborhood of $2$ in \cite{PortierLog2026}.

Previously published explicit analytical bounds fall into three groups:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
\item \emph{Upper bounds on $[1, 2]$:} The time-change comparison \cite[Corollary~2(i)]{BisewskiDebickiRolski2022a} combined with subadditivity of $\cH_\alpha(T) - 1$ and the Brownian Wills formula $\cH_1(s) = (2 + s)\Phi(\sqrt{s/2}) + \sqrt{2s}\,\phi(\sqrt{s/2})$ yields $\cH_\alpha \le \overline{\cH}_\alpha^{\mathrm{TC}} \triangleq \inf_{s > 0} (\cH_1(s) - 1)/s^{1/\alpha}$, while D\k{e}bicki and Kisowski \cite[Theorem~3.1]{DebickiKisowski2008} proved the finite-horizon product bound
\begin{equation}\label{eq:dk-product}
\cH_\alpha \le U_{\mathrm{DK},3.1}(\alpha) \triangleq \inf_{T > 0}\frac{\cH_1((2-\alpha)T)\bigl(1 + T\sqrt{(\alpha-1)/\pi}\bigr)}{T}.
\end{equation}
\item \emph{Lower bounds on $\ocinterval{0}{2}$:} Michna \cite[Theorem~1]{Michna2017} proved
\begin{equation}\label{eq:lb-michna}
\cH_\alpha \ge \underline{\cH}_\alpha^{\mathrm{M}} \triangleq \frac{\alpha}{2^{2 + 2/\alpha}\,\Gamma(1/\alpha)},
\end{equation}
which falls short of $\cH_\alpha$ by factors of $4$ to $16$ on $[1, 2]$ ($0.1099$ at $\alpha = 1.5$, $0.1410$ at $\alpha = 2$).
\item \emph{Upper bounds on $\ocinterval{0}{1}$:} Shao \cite{Shao1996} and Borovkov, Mishura, Novikov, and Zhitlukhin \cite[Remark~6]{BMNZ2018} obtained $\cH_\alpha < \overline{\cH}_\alpha^{\mathrm{BMNZ}} \triangleq (21.23\,\alpha)^{1/\alpha}$.
\end{enumerate}

On $\oointerval{1}{2}$, these earlier enclosures leave multiplicative ratios $U/L$ between $5$ and $19$ (e.g., $[0.1099, 1.7101]$, ratio $15.6$, at $\alpha = 1.5$). Our certified bounds narrow $U/L$ to at most $1.49$ across all twenty tested exponents ($[0.6532, 0.8874]$ at $\alpha = 1.5$, $1.054$ at $\alpha = 1.9$, $1.002$ at $\alpha = 1.998$; Tables~\ref{tab:known-values}--\ref{tab:comparison-12} and Figure~\ref{fig:comparison-bounds}).

\begin{table}[!ht]
\centering\small
\caption{Certified outward-rounded bounds on $\cH_\alpha$ proved in this paper alongside published Monte Carlo estimates \cite{DiekerYakir2014, Choi2015} (given for comparison only and used in no proof).}
\label{tab:known-values}
\begin{tabular}{@{}llrrrcr@{}}
\toprule
 & & \multicolumn{2}{c}{Proved} & \multicolumn{3}{c}{Simulated} \\
\cmidrule(lr){3-4}\cmidrule(l){5-7}
$\alpha$ & Exact & Lower & Upper & DY & DY bounds & Choi \\
\midrule
$0.7$ & -- & $0.2346$ & $30.7$ & $1.1888$ & -- & -- \\
$0.75$ & -- & $0.2814$ & $24.7$ & $1.1544$ & -- & -- \\
$0.8$ & -- & $0.3268$ & $20.3$ & $1.1184$ & -- & $1.0638$ \\
$0.85$ & -- & $0.3703$ & $16.9$ & $1.0856$ & -- & -- \\
$0.9$ & -- & $0.4111$ & $14.3$ & $1.0539$ & -- & $1.0263$ \\
$0.95$ & -- & $0.4494$ & $12.2$ & $1.0236$ & -- & -- \\
$1$ & $1$ & -- & -- & $0.9947$ & $[0.9837,1.0250]$ & $0.9834$ \\
$1.05$ & -- & $0.8124$ & $1.0253$ & $0.9674$ & $[0.9582,0.9956]$ & -- \\
$1.1$ & -- & $0.7564$ & $1.0358$ & $0.9424$ & $[0.9339,0.9687]$ & $0.9391$ \\
$1.15$ & -- & $0.7209$ & $1.0355$ & $0.9191$ & $[0.9111,0.9436]$ & -- \\
$1.2$ & -- & $0.6967$ & $1.0269$ & $0.8963$ & $[0.8889,0.9190]$ & $0.8962$ \\
$1.25$ & -- & $0.6806$ & $1.0121$ & $0.8743$ & $[0.8674,0.8953]$ & -- \\
$1.3$ & -- & $0.6668$ & $0.9926$ & $0.8533$ & $[0.8469,0.8727]$ & $0.8536$ \\
$1.35$ & -- & $0.6572$ & $0.9695$ & $0.8323$ & $[0.8264,0.8501]$ & -- \\
$1.4$ & -- & $0.6505$ & $0.9438$ & $0.8121$ & $[0.8067,0.8285]$ & $0.8149$ \\
$1.45$ & -- & $0.6492$ & $0.9163$ & $0.7923$ & $[0.7874,0.8073]$ & -- \\
$1.5$ & -- & $0.6532$ & $0.8874$ & $0.7727$ & $[0.7682,0.7864]$ & $0.7758$ \\
$1.55$ & -- & $0.6548$ & $0.8576$ & $0.7531$ & $[0.7491,0.7655]$ & -- \\
$1.6$ & -- & $0.6542$ & $0.8273$ & $0.7342$ & $[0.7306,0.7453]$ & $0.7395$ \\
$1.65$ & -- & $0.6516$ & $0.7967$ & $0.7156$ & $[0.7123,0.7255]$ & -- \\
$1.7$ & -- & $0.6470$ & $0.7658$ & $0.6970$ & $[0.6941,0.7058]$ & $0.7023$ \\
$1.75$ & -- & $0.6402$ & $0.7347$ & $0.6782$ & $[0.6757,0.6859]$ & -- \\
$1.8$ & -- & $0.6316$ & $0.7035$ & $0.6585$ & $[0.6563,0.6651]$ & $0.6647$ \\
$1.85$ & -- & $0.6206$ & $0.6719$ & $0.6384$ & $[0.6366,0.6440]$ & -- \\
$1.9$ & -- & $0.6072$ & $0.6395$ & $0.6176$ & $[0.6161,0.6223]$ & $0.6241$ \\
$1.95$ & -- & $0.5902$ & $0.6055$ & $0.5944$ & $[0.5932,0.5981]$ & -- \\
$1.998$ & -- & $0.5660$ & $0.5668$ & $0.5663$ & $[0.5654,0.5692]$ & $0.5718$ \\
$2$ & $1/\sqrt{\pi}$ & -- & -- & -- & -- & -- \\
\bottomrule

\end{tabular}
\end{table}

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/bounds.pdf}
\caption{Proved bounds on $\cH_\alpha$ (shaded), simulated values of \cite{DiekerYakir2014}, and the two exact values. (a) $1 \le \alpha \le 2$: bounds of this paper, earlier bounds (dotted: $\underline{\cH}_\alpha^{\mathrm{M}}$ and $\min(\overline{\cH}_\alpha^{\mathrm{TC}}, U_{\mathrm{DK},3.1})$), and former conjecture $1/\Gamma(1/\alpha)$, which lies below the lower bound for $\alpha \ge 1.76$ (Theorem~\ref{cor:nonasymp-disproof}). (b) $0 < \alpha \le 2$: the upper bound is $(21.23\,\alpha)^{1/\alpha}$ of \cite{BMNZ2018} for $\alpha < 0.45$ and Proposition~\ref{prop:alpha-le-1} for $0.45 \le \alpha < 1$; the lower bound is Theorem~\ref{thm:lb-hw} for $0.1 \le \alpha < 1$ and Proposition~\ref{prop:lower-all} for $\alpha < 0.1$. Segments join the evaluated points of the bounds of this paper. The ratio of the two bounds grows like $31.24^{(1+o(1))/\alpha}$ as $\alpha \downarrow 0$. The bounds for $\alpha < 1$ do not become exact as $\alpha \uparrow 1$, hence the jump at $\alpha = 1$.}
\label{fig:comparison-bounds}
\end{figure}

\subsection{Main results}\label{subsec:main}

We first state the two main consequences near $\alpha = 2$, proved in Section~\ref{sec:hw-lower} from the general bounds that follow.

\begin{mainresult}
\begin{theorem}[Failure of $\cH_\alpha=1/\Gamma(1/\alpha)$ on an interval]\label{cor:nonasymp-disproof}
For every $\alpha\in\cointerval{1.76}{2}$, one has $\cH_\alpha>1/\Gamma(1/\alpha)$.
\end{theorem}
\end{mainresult}

The proof of Theorem~\ref{cor:nonasymp-disproof} is computer-assisted, using seventeen evaluations in interval arithmetic.

\begin{theorem}[Explicit two-sided bound near $\alpha=2$]\label{cor:near-two}
For every $\varepsilon\in\ocinterval{0}{0.03}$,
\begin{equation}\label{eq:near-two}
1+\frac\varepsilon4\log\frac1\varepsilon-0.38\,\varepsilon\ \le\ \sqrt\pi\,\cH_{2-\varepsilon}\ \le\ 1+\frac\varepsilon4\log\frac1\varepsilon+0.72\,\varepsilon.
\end{equation}
\end{theorem}

For the general upper bound on $\oointerval{1}{2}$, Young's inequality $|t|^\alpha \le \lambda|t| + \mu t^2$ with $\lambda \triangleq (2-\alpha)\gamma^{\alpha-1}$ and $\mu \triangleq (\alpha-1)\gamma^{-(2-\alpha)}$ ($\gamma > 0$) majorizes the variogram of $B_\alpha$ by that of $W_{\lambda, \mu}(t) \triangleq \sqrt{\lambda}\,B_1(t) + \sqrt{\mu}\,t Z_0$ ($Z_0 \sim \mathcal{N}(0,1)$ independent of $B_1$). Variogram comparison (Lemma~\ref{lem:slepian-exp}) yields $\cH_\alpha \le \cH_{W_{\lambda,\mu}} = \sqrt{\mu/\pi}\,F(\kappa)$ where $\kappa \triangleq \sqrt{\mu}/\lambda$ and $F(\kappa)$ is the parabolic Brownian functional below.

\begin{definition}[Parabolic Brownian supremum and its exponential functional]\label{def:parabolic-sup}
For $\kappa > 0$, let $M_+(\kappa)$ and $M_-(\kappa)$ be independent copies of $M_+(\kappa) \triangleq \sup_{u \ge 0}(\sqrt{2}\,B_1(u) - u - \kappa^2 u^2)$, with survival function $G_\kappa(x) \triangleq \PP(M_+(\kappa) \ge x)$ ($x \ge 0$), and set
\begin{equation}\label{eq:def-Fkappa}
F(\kappa) \triangleq \EE\!\left[\exp\bigl(\max(M_+(\kappa), M_-(\kappa))\bigr)\right] = 1 + \int_0^\infty e^x\bigl(2G_\kappa(x) - G_\kappa(x)^2\bigr)\dd x.
\end{equation}
\end{definition}

Let $0 > a_1 > a_2 > \dots$ be the real zeros of $\Ai$. For $q \in \R$ and $z \in \C$, define
\begin{equation}\label{eq:def-cJ}
\cJ(z; q) \triangleq \int_0^\infty \exp\!\left((z - q^2)s - q s^2 - \frac{s^3}{3}\right)\dd s, \qquad
\cR(z; q) \triangleq \cJ(z; q) - \frac{1}{q^2 - z},
\end{equation}
and put $u_0 \triangleq \frac12\kappa^{-2/3}$, $c_{\mathrm{sh}} \triangleq u_0^2 = \frac14\kappa^{-4/3}$. Define the elementary bounds
\begin{align}
F_{\mathrm{pw}}(\kappa) &\triangleq 1 + \int_0^\infty \frac{1 + u}{6\kappa^2}\!\left(2\exp\!\left(-\frac{u^2(2u + 3)}{108\kappa^2}\right) - \exp\!\left(-\frac{u(4u^2 + 15u + 18)}{108\kappa^2}\right)\right)\dd u, \label{eq:def-Fpw}\\
F_{\mathrm{elem}}(\kappa) &\triangleq \inf_{b > 0}\exp\!\left(\frac{b^2}{4\kappa^2}\right)\!\left(1 + \frac{2}{b} - \frac{1}{1 + 2b}\right). \label{eq:def-Felem}
\end{align}

\begin{mainresult}
\begin{theorem}[Upper bounds for {$\alpha\in\oointerval{1}{2}$}]\label{thm:ub-main}
Let $\alpha \in \oointerval{1}{2}$, and for $\gamma > 0$ set $\lambda \triangleq (2 - \alpha)\gamma^{\alpha - 1}$, $\mu \triangleq (\alpha - 1)\gamma^{-(2 - \alpha)}$, and $\kappa \triangleq \sqrt{\mu}/\lambda = \frac{\sqrt{\alpha - 1}}{2 - \alpha}\,\gamma^{-\alpha/2}$.
\begin{enumerate}[label=(\alph*), leftmargin=2.2em]
\item \emph{Exact Young--Slepian--Airy bound.} One has
\begin{equation}\label{eq:ub-airy}
\cH_\alpha \le \overline{\cH}_\alpha^{\mathrm{Airy}} \triangleq \inf_{\kappa > 0} \sqrt{\frac{\alpha - 1}{\pi}} \left(\frac{(2 - \alpha)\kappa}{\sqrt{\alpha - 1}}\right)^{\!\!(2 - \alpha)/\alpha} F(\kappa),
\end{equation}
where for $\kappa > 0$ and $x > 0$, $G_\kappa(x)$ admits both the vertical-contour integral and the uniformly convergent Airy-zero series
\begin{align}
e^x G_\kappa(x) &= \frac{1}{\pi}\int_0^\infty \RePart\!\left[\cJ(c_{\mathrm{sh}} + i w; u_0)\,\frac{e^{x/2}\Ai(c_{\mathrm{sh}} + \kappa^{2/3} x + i w)}{\Ai(c_{\mathrm{sh}} + i w)}\right]\dd w, \label{eq:G-contour}\\
G_\kappa(x) &= e^{-x/2}\!\left[\frac{\Ai(c_{\mathrm{sh}} + \kappa^{2/3} x)}{\Ai(c_{\mathrm{sh}})} + \sum_{k=1}^\infty \cR(a_k; u_0)\,\frac{\Ai(a_k + \kappa^{2/3} x)}{\Ai'(a_k)}\right]. \label{eq:G-airy-series}
\end{align}
\item \emph{Elementary bounds.} For every $\kappa > 0$, $F(\kappa) \le F_{\mathrm{pw}}(\kappa) \le F_{\mathrm{elem}}(\kappa)$, whence $\cH_\alpha \le \overline{\cH}_\alpha^{\mathrm{Airy}} \le \overline{\cH}_\alpha^{\mathrm{pw}} \le \overline{\cH}_\alpha^{\mathrm{elem}}$.
\item \emph{Endpoint limits, $\alpha \uparrow 2$ rate, and extensions.} As $\alpha \downarrow 1$, $\overline{\cH}_\alpha^{\mathrm{Airy}}, \overline{\cH}_\alpha^{\mathrm{pw}} \to 1 = \cH_1$ and $\overline{\cH}_\alpha^{\mathrm{elem}} \to \sqrt{2e/\pi} \approx 1.3155$; as $\alpha \uparrow 2$, all three converge to $1/\sqrt{\pi} = \cH_2$, with
\begin{equation}\label{eq:ub-log-rate}
\cH_{2 - \varepsilon} \le \overline{\cH}_{2 - \varepsilon}^{\mathrm{elem}} \le \frac{1}{\sqrt{\pi}} + \frac{1}{4\sqrt{\pi}}\,\varepsilon\log\!\left(\frac{1}{\varepsilon}\right) + \frac{3\cdot 4^{-1/3} - 1/2}{\sqrt{\pi}}\,\varepsilon + O\!\left(\varepsilon^2\log^2(1/\varepsilon)\right).
\end{equation}
Moreover, for every $T > 0$, $\delta > 0$, and $\gamma > 0$,
\begin{equation}\label{eq:ub-HT-Hdelta}
\cH_\alpha(T) \le \frac{\sqrt{\mu}}{\sqrt{\pi}}\,T\,F(\kappa) + \EE\!\left[e^{M_+(\kappa)}\right] \qquad \text{and} \qquad \cH_\alpha^\delta \le \cH_{W_{\lambda, \mu}}^\delta \le \frac{\sqrt{\mu}}{\sqrt{\pi}}\,F(\kappa).
\end{equation}
\end{enumerate}
\end{theorem}
\end{mainresult}

Whereas \eqref{eq:def-Fkappa} involves $G_\kappa^2$, conditioning on the random slope over a short interval reduces $F(\kappa)$ to one-dimensional integrals with an explicit truncation error; this formula produces all upper bounds for $\alpha > 1$ in Table~\ref{tab:known-values}.

\begin{theorem}[One-dimensional formula for $F$]\label{thm:F-formula}
Let $\kappa > 0$, and let $Q \sim \mathcal{N}(m, \frac12\kappa^{2/3})$ with $m \triangleq \frac12\kappa^{-2/3}$. Then
\begin{equation}\label{eq:F-formula}
F(\kappa) = \frac{\sqrt\pi}{\kappa}\left\{\frac12 - \kappa^{2/3}\left(\EE\!\left[\frac{\Ai'(Q^2)}{\Ai(Q^2)}\right] + \sum_{k=1}^\infty \EE\bigl[\cR(a_k; Q)\bigr]\right)\right\}.
\end{equation}
For every $k \ge 1$, $\EE|\cR(a_k; Q)| \le 2\,\EE|Q|\,|a_k|^{-3} + 2|a_k|^{-4}$, and
\begin{equation}\label{eq:F-gauss}
\EE[\cJ(a_k; Q)] = \int_0^\infty \frac{1}{\sqrt{1 + \kappa^{2/3} s}}\exp\!\left(a_k s - \frac{s^3}{3} - \frac{m^2 s + m s^2 - \frac14\kappa^{2/3} s^4}{1 + \kappa^{2/3} s}\right)\dd s.
\end{equation}
\end{theorem}

On the lower side, restricting to $\delta\Z$ and telescoping yields $\cH_\alpha \ge \cH_\alpha^\delta = \delta^{-1}(1 - \EE[\sup_{m\ge 1} A_m])$ with $A_m \triangleq \min(1, e^{X_\alpha(m\delta)})$ (Proposition~\ref{prop:telescoping}). Keeping only a subset $J_m \subset \{1, \dots, m-1\}$ of predecessors in each record increment $(A_m - \max_{1\le j<m} A_j)_+$ yields the Hunter--Worsley lower bound below, with explicit tail remainder
\begin{equation}\label{eq:def-RN}
R_{N, \delta}(\alpha) \triangleq \frac{2}{\delta^2}\int_{N\delta}^\infty \bar{\Phi}\!\left(\frac{t^{\alpha/2}}{\sqrt{2}}\right)\dd t, \qquad N \ge 1.
\end{equation}

\begin{mainresult}
\begin{theorem}[Hunter--Worsley lower bounds]\label{thm:lb-hw}
Let $\alpha \in \ocinterval{0}{2}$, $\delta > 0$, $N \ge 2$, and let $\emptyset \neq J_m \subset \{1, \dots, m-1\}$ for $2 \le m \le N$. Then
\begin{equation}\label{eq:lb-hw-general}
\cH_\alpha \ge \cH_\alpha^\delta \ge \frac{1}{\delta}\!\left(2\Phi\!\left(\frac{\delta^{\alpha/2}}{\sqrt{2}}\right) - 1 - \sum_{m=2}^N \EE\!\left[\Bigl(A_m - \max_{j \in J_m} A_j\Bigr)_{\!+}\right]\right) - R_{N, \delta}(\alpha).
\end{equation}
Moreover: (a) if $|J_m| \le 2$, the summand is a finite alternating sum of normal orthant probabilities in dimension $\le |J_m| + 1$; (b) enlarging $J_m$ increases the bound; (c) at $\alpha = 2$, every summand vanishes if $m - 1 \in J_m$, recovering $\cH_2 = 1/\sqrt{\pi}$ as $N \to \infty$ and $\delta \downarrow 0$.
\end{theorem}
\end{mainresult}

To extend certified pointwise evaluations of \eqref{eq:lb-hw-general} across intervals of $\alpha$, we use the monotonicity of the lattice constant at a fixed step variogram $u = \delta^\alpha$ (which follows from variogram comparison \cite{DebickiHashorva2020}), and near $\alpha = 2$ we bound all record increments in closed form.

\begin{proposition}[Monotonicity at a fixed local scale]\label{prop:monotone}
For $\alpha \in \ocinterval{0}{2}$ and $u > 0$, $\Lambda(\alpha, u) \triangleq \delta\,\cH_\alpha^\delta$ with $\delta = u^{1/\alpha}$ is nondecreasing in $\alpha$ and $u$. Hence, for $0 < \alpha_0 \le \alpha \le 2$ and $\delta_0 > 0$,
\begin{equation}\label{eq:transport}
\cH_\alpha \ge \delta_0^{\,1 - \alpha_0/\alpha}\,\cH_{\alpha_0}^{\delta_0}.
\end{equation}
\end{proposition}

\begin{theorem}[Closed-form lower bound for {$\alpha\in\oointerval12$}]\label{thm:closed}
Let $\alpha \in \oointerval{1}{2}$ and $0 < a \le 1$. For $k \ge 1$, set
\begin{equation}\label{eq:def-rho-k}
\rho_k \triangleq \frac{(k+1)^\alpha - k^\alpha - 1}{2k^{\alpha/2}} \in \oointerval{0}{1}, \qquad
c_k \triangleq a\,\frac{k^{\alpha/2} + \rho_k}{\sqrt{1 - \rho_k^2}}, \qquad
\Psi(c) \triangleq \tfrac12\bigl[(1 + c^2)\bar\Phi(c) - c\,\phi(c)\bigr].
\end{equation}
Then, with $\delta = (2a^2)^{1/\alpha}$, $0 < \Psi(c) \le \phi(c)/c^3$ ($c > 0$) and
\begin{equation}\label{eq:closed-lower}
\cH_\alpha \ge \cH_\alpha^\delta \ge \frac1\delta\left[2\Phi(a) - 1 - 2a\,\phi(a)\sum_{k=1}^\infty \frac{1 - \rho_k^2}{\rho_k^2}\,\Psi(c_k)\right].
\end{equation}
\end{theorem}

Theorem~\ref{thm:closed} combined with the Airy upper bound gives Theorem~\ref{cor:near-two}; combining Theorem~\ref{cor:near-two} with seventeen interval certificates from Theorem~\ref{thm:lb-hw} ($J_m = \{1, m-1\}$) transported via Proposition~\ref{prop:monotone} proves Theorem~\ref{cor:nonasymp-disproof}. (In the companion paper \cite{PortierLog2026}, the exact order-$\varepsilon$ coefficient in \eqref{eq:near-two} is shown to exist, with simulated value $0.291 \pm 0.002$.)

Closer to $\alpha = 1$, a two-predecessor Hunter--Worsley bound loses precision because late records persist. Slepian comparison against a Gaussian walk plus a shared random slope recovers both exact endpoints $\alpha = 1$ and $\alpha = 2$.

\begin{theorem}[Comparison with a random slope on the lattice]\label{thm:slope}
Let $\alpha \in [1, 2]$, $\delta > 0$, $M \ge 1$, and $0 = c_0 \le c_1 \le \cdots \le c_M$ ($c_m \triangleq c_M$ for $m > M$). Set $v_m \triangleq m^\alpha - c_m^2$, and suppose $v_0 \le v_1 \le \cdots \le v_M$ and
\begin{equation}\label{eq:slope-condition}
c_j(c_k - c_j) \le \tfrac12\bigl(k^\alpha - j^\alpha - (k-j)^\alpha\bigr), \qquad 1 \le j < k \le M.
\end{equation}
Let $\mathcal{E}_0, \mathcal{E}_1 \sim \mathrm{Exp}(1)$ be independent of the independent-increment Gaussian walk $(S_m(z))_{0\le m\le M}$ with mean $\sqrt2\,\delta^{\alpha/2} z c_m - \delta^\alpha m^\alpha$ and variance $2\delta^\alpha v_m$. Then
\begin{equation}\label{eq:slope-bound}
\cH_\alpha \ge \cH_\alpha^\delta \ge \frac1\delta\int_{-\infty}^\infty \phi(z)\,p(z)\dd z, \qquad
p(z) \triangleq \PP\Bigl(\mathcal{E}_0 + \max_{1\le m\le M} S_m(z) \le 0,\; \mathcal{E}_0 + S_M(z) + \mathcal{E}_1 \le 0\Bigr).
\end{equation}
\end{theorem}

The integrand $p(z)$ is evaluated by a one-dimensional recursion in $m$. Taking a capped linear slope recovers both endpoints explicitly:

\begin{theorem}[Capped linear slope for {$\alpha\in[1,2]$}]\label{thm:lb-2c}
For $\alpha \in [1, 2]$ and $L > 0$, set $\rho_{\alpha, L} \triangleq \sqrt{2(1 - 2^{1-\alpha})L^{\alpha-2}}$, $c(t) \triangleq \rho_{\alpha, L}\min(t, L)$, and $v(t) \triangleq t^\alpha - c(t)^2$. Then $v$ is nondecreasing on $\cointerval{0}{\infty}$, and $Y_{\alpha, L}(t) \triangleq c(t) Z_0 + \widetilde{B}_1(v(t))$ ($Z_0 \sim \mathcal{N}(0,1)$ independent of standard Brownian motion $\widetilde{B}_1$) satisfies $\Var(Y_{\alpha, L}(t)) = t^\alpha$ and $\Cov(Y_{\alpha, L}(s), Y_{\alpha, L}(t)) \le \Cov(B_\alpha(s), B_\alpha(t))$ for all $s, t \ge 0$. Consequently, with $\widetilde{X}_{\alpha, L}(t) \triangleq \sqrt2\,Y_{\alpha, L}(t) - t^\alpha$:
\begin{enumerate}[label=(\alph*), leftmargin=2.2em]
\item $\cH_\alpha \ge \cH_\alpha^\delta \ge \underline{\cH}_\alpha^{\mathrm{2C}}(\delta, L) \triangleq \delta^{-1}\EE[(1 - \sup_{m\ge 1} e^{\widetilde{X}_{\alpha, L}(m\delta)})_+]$ for all $\delta, L > 0$;
\item for every $M \ge \lceil L/\delta\rceil$, $\underline{\cH}_\alpha^{\mathrm{2C}}(\delta, L)$ is bounded below by the Markov integral \eqref{eq:slope-bound} with $c_m = \delta^{-\alpha/2} c(m\delta)$;
\item $\sup_{\delta, L > 0} \underline{\cH}_1^{\mathrm{2C}}(\delta, L) = 1 = \cH_1$ and $\sup_{\delta, L > 0} \underline{\cH}_2^{\mathrm{2C}}(\delta, L) = 1/\sqrt{\pi} = \cH_2$.
\end{enumerate}
\end{theorem}

For $\alpha \in \ocinterval{0}{1}$, $|h|^\alpha$ is concave and cannot be dominated by $\lambda|h| + \mu h^2$. Pairing subadditivity of $\cH_\alpha(T) - 1$ with Vitale's Wills inequality \cite{Vitale1996} and midpoint-shifted Gaussian concentration improves upon $\overline{\cH}_\alpha^{\mathrm{BMNZ}}$ \cite[Remark~6]{BMNZ2018} on $[0.45, 0.95]$ (Figure~\ref{fig:comparison-bounds}(b)).

\begin{proposition}[Upper bounds for {$\alpha\in\ocinterval{0}{1}$}]\label{prop:alpha-le-1}
With $\mathfrak{m}_\alpha \triangleq \EE[\sup_{t\in[0,1]} B_\alpha(t)]$ and $d_{k,m} \triangleq \max(|\frac{k-1}{m} - \frac12|, |\frac{k}{m} - \frac12|)$ ($1 \le k \le m$), for every $\alpha \in \ocinterval{0}{2}$,
\begin{equation}\label{eq:ub-vitale-sub}
\cH_\alpha \le \bigl(\sqrt2\,\mathfrak{m}_\alpha\bigr)^{2/\alpha}\inf_{x>0}\frac{e^x - 1}{x^{2/\alpha}}, \qquad
\mathfrak{m}_\alpha \le \inf_{m \ge 2}\frac{1}{1 - m^{-\alpha/2}}\inf_{\theta > 0}\frac{1}{\theta}\log\!\left(\sum_{k=1}^m \exp\!\left(\frac{\theta^2 d_{k, m}^\alpha}{2}\right)\right).
\end{equation}
\end{proposition}

On the lower side, a union bound on a sparse lattice gives an explicit bound for every $\alpha$, which determines the behavior of the lower curve in Figure~\ref{fig:comparison-bounds}(b) near $\alpha = 0$.

\begin{proposition}[Explicit lower bound for {$\alpha\in\ocinterval{0}{2}$}]\label{prop:lower-all}
For every $\alpha \in \ocinterval{0}{2}$,
\begin{equation}\label{eq:lower-all}
\cH_\alpha \ge \underline{\cH}_\alpha^{0} \triangleq \frac{\sqrt\pi}{4 \cdot 4^{1/\alpha}\,\Gamma\bigl(\frac1\alpha + \frac12\bigr)}, \qquad
\frac{\underline{\cH}_\alpha^{0}}{\underline{\cH}_\alpha^{\mathrm{M}}} = \frac{\sqrt\pi\,\Gamma\bigl(\frac1\alpha + 1\bigr)}{\Gamma\bigl(\frac1\alpha + \frac12\bigr)} \ge \frac\pi2 .
\end{equation}
\end{proposition}

\begin{proof}
Let $Z \sim \mathcal{N}(0,1)$ and $\delta > 0$. Since $\EE[A_m] = 2\bar\Phi((m\delta)^{\alpha/2}/\sqrt2) = \PP(2Z^2 > (m\delta)^\alpha)$ is decreasing in $m$, Proposition~\ref{prop:telescoping} gives
\[
\delta\,\cH_\alpha^\delta \ge 1 - \sum_{m=1}^\infty \EE[A_m] \ge 1 - \frac1\delta\int_0^\infty \PP(2Z^2 > t^\alpha)\dd t = 1 - \frac S\delta,
\]
where
\[
S \triangleq \EE\bigl[(2Z^2)^{1/\alpha}\bigr] = \frac{4^{1/\alpha}}{\sqrt\pi}\,\Gamma\Bigl(\frac1\alpha + \frac12\Bigr).
\]
With $\delta = 2S$ this is $\cH_\alpha \ge \cH_\alpha^\delta \ge 1/(4S)$. The formula for the ratio follows from \eqref{eq:lb-michna}. The function $x \mapsto \Gamma(x+1)/\Gamma(x+\frac12)$ is increasing on $\oointerval{0}{\infty}$, and its value at $x = \frac12$ is $\Gamma(\frac32) = \frac{\sqrt\pi}2$.
\end{proof}

Finally, filling each lattice cell with an independent Brownian bridge yields a simulable constant that brackets $\cH_\alpha$ with known discretization sign.

\begin{definition}[Interpolation by Brownian bridges]\label{def:bridge}
For $\delta > 0$ and independent standard Brownian bridges $(\beta_k)_{k\in\Z}$ on $[0, 1]$ independent of $B_\alpha$, set
\begin{equation}\label{eq:def-bridge}
\overline{X}_{\alpha,\delta}\bigl((k+r)\delta\bigr) \triangleq (1-r)X_\alpha(k\delta) + r X_\alpha((k+1)\delta) + \sqrt2\,\delta^{\alpha/2}\beta_k(r), \qquad k \in \Z,\; r \in [0, 1],
\end{equation}
$C_k \triangleq \max_{0\le r\le 1} e^{\overline{X}_{\alpha,\delta}((k+r)\delta)}$, and $\overline{\cH}_\alpha^\delta \triangleq \lim_{n\to\infty}(n\delta)^{-1}\EE[\max_{0\le k<n} C_k]$.
\end{definition}

\begin{theorem}[Bracketing by Brownian interpolation]\label{thm:bridge}
For every $\alpha \in \ocinterval{0}{2}$ and $\delta > 0$:
\begin{enumerate}[label=(\alph*), leftmargin=2.2em]
\item The limit $\overline{\cH}_\alpha^\delta$ exists and equals $\delta^{-1}\EE[(C_0 - \sup_{k\ge 1} C_k)_+]$.
\item If $\alpha \in [1, 2]$, then $\cH_\alpha^\delta \le \cH_\alpha \le \overline{\cH}_\alpha^\delta \le \delta^{-1}(\cH_1(\delta^\alpha) - 1)$; if $\alpha \in \ocinterval{0}{1}$, then $\cH_\alpha^\delta \le \overline{\cH}_\alpha^\delta \le \cH_\alpha$. In particular, $\overline{\cH}_1^\delta = 1$.
\item With $\beta_k^* \triangleq \max_{0\le r\le 1} \beta_k(r)$ ($\PP(\beta_k^* > x) = e^{-2x^2}$), for every $n \ge 1$,
\begin{equation}\label{eq:bridge-gap}
0 \le \overline{\cH}_\alpha^\delta - \cH_\alpha^\delta \le \frac{\cH_\alpha(n\delta)}{n\delta}\Bigl(\EE\bigl[\exp\bigl(\sqrt2\,\delta^{\alpha/2}\max_{0\le k<n}\beta_k^*\bigr)\bigr] - 1\Bigr),
\end{equation}
which is $O(\delta^{\alpha/2}\sqrt{\log(1/\delta)})$ as $\delta \downarrow 0$ for $n = \lceil 1/\delta\rceil$.
\end{enumerate}
\end{theorem}

\subsection{Comparison with earlier bounds and organization}\label{subsec:literature}

Table~\ref{tab:comparison-12} and Figure~\ref{fig:comparison-bounds}(a) compare our certified enclosures with Michna's lower bound \eqref{eq:lb-michna}, the time-change bound of \cite{BisewskiDebickiRolski2022a}, and D\k{e}bicki--Kisowski's product bound \eqref{eq:dk-product} (which uses the same comparator at fixed $\gamma = 1$, losing precision from the finite-horizon product; evaluating $\cH_{W_{\lambda,\mu}}$ exactly via Theorem~\ref{thm:F-formula} and optimizing $\gamma$ removes both losses and recovers the exact $\alpha \uparrow 2$ logarithmic rate). Note that \cite[Theorem~3.2]{DebickiKisowski2008} gives a second estimate near $\alpha = 1$ not listed in the table.

\begin{table}[!ht]
\centering\small
\caption{Comparison with earlier proved bounds (rounded outwards). $L$ is the larger of Theorem~\ref{thm:lb-hw} ($J_m=\{1,m-1\}$) and Theorem~\ref{thm:slope}; $U$ is \eqref{eq:ub-airy} computed via Theorem~\ref{thm:F-formula}.}
\label{tab:comparison-12}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
 & \multicolumn{2}{c}{Lower bounds} & \multicolumn{3}{c}{Upper bounds} & \\
\cmidrule(lr){2-3}\cmidrule(lr){4-6}
$\alpha$ & Michna \cite{Michna2017} & $L$ & $U$ & Time change \cite{BisewskiDebickiRolski2022a} & Product \cite{DebickiKisowski2008} & $U/L$ \\
\midrule
$1.000$ & $0.06250$ & $1.00000$ & $1.00000$ & $1.00000$ & $1.00000$ & $1.000$ \\
$1.050$ & $0.06807$ & $0.81247$ & $1.02526$ & $1.21099$ & $2.15766$ & $1.262$ \\
$1.100$ & $0.07347$ & $0.75647$ & $1.03578$ & $1.35540$ & $2.34866$ & $1.370$ \\
$1.250$ & $0.08854$ & $0.68066$ & $1.01207$ & $1.62357$ & $2.52919$ & $1.487$ \\
$1.300$ & $0.09318$ & $0.66680$ & $0.99253$ & $1.67112$ & $2.53382$ & $1.489$ \\
$1.500$ & $0.10990$ & $0.65324$ & $0.88735$ & $1.71003$ & $2.40670$ & $1.359$ \\
$1.750$ & $0.12712$ & $0.64029$ & $0.73468$ & $1.52731$ & $1.98236$ & $1.148$ \\
$1.850$ & $0.13304$ & $0.62067$ & $0.67185$ & $1.40357$ & $1.70439$ & $1.083$ \\
$1.900$ & $0.13582$ & $0.60724$ & $0.63950$ & $1.33019$ & $1.52081$ & $1.054$ \\
$1.950$ & $0.13848$ & $0.59023$ & $0.60544$ & $1.24538$ & $1.27488$ & $1.026$ \\
$1.998$ & $0.14094$ & $0.56609$ & $0.56672$ & $1.13642$ & $0.76284$ & $1.002$ \\
$2.000$ & $0.14104$ & $0.56418$ & $0.56419$ & $1.12838$ & $0.56419$ & $1.000$ \\
\bottomrule

\end{tabular}
\end{table}

\noindent\emph{Organization.} Section~\ref{sec:gaussian-comparison} proves exponential variogram comparison, Proposition~\ref{prop:monotone}, and $\cH_{W_{\lambda,\mu}} = \sqrt{\mu/\pi}\,F(\kappa)$. Section~\ref{sec:parabolic-airy} derives the Airy and elementary formulas and proves Theorems~\ref{thm:ub-main} and~\ref{thm:F-formula}. Section~\ref{sec:hw-lower} proves discrete telescoping, Theorems~\ref{thm:lb-hw}, \ref{thm:closed}, \ref{cor:near-two}, and~\ref{cor:nonasymp-disproof}. Section~\ref{sec:2c-lower} proves Theorems~\ref{thm:slope} and~\ref{thm:lb-2c}. Sections~\ref{sec:alpha-le-1} and~\ref{sec:bridge} prove Proposition~\ref{prop:alpha-le-1} and Theorem~\ref{thm:bridge} (with two-sided simulations). Section~\ref{sec:consequences} collects lattice bounds, the sharpened Airy $\alpha \uparrow 2$ expansion, and the transfer to Gaussian tails and Piterbarg constants.

\section{Gaussian Comparison and Young Variogram Majorization}\label{sec:gaussian-comparison}

For stationary Brown--Resnick processes ($f \equiv 0$), the comparison principle below is \cite[Theorem~3.1]{DebickiHashorva2020}; we give a brief self-contained Gaussian interpolation proof covering bounded deterministic drifts $f$.

\begin{lemma}[Exponential Gaussian variogram comparison]\label{lem:slepian-exp}
Let $K \subset \R$ be nonempty compact, $f : K \to \R$ bounded measurable, and $U^{(0)}, U^{(1)}$ centered continuous Gaussian processes on $K$ with variances $v_\ell(t) \triangleq \Var(U^{(\ell)}(t))$. If $\EE[(U^{(0)}(t) - U^{(0)}(s))^2] \le \EE[(U^{(1)}(t) - U^{(1)}(s))^2]$ for all $s, t \in K$, then
\begin{equation}\label{eq:slepian-exp-concl}
\EE\!\left[\sup_{t \in K} \exp\!\bigl(\sqrt{2}\,U^{(0)}(t) - v_0(t) - f(t)\bigr)\right] \le \EE\!\left[\sup_{t \in K} \exp\!\bigl(\sqrt{2}\,U^{(1)}(t) - v_1(t) - f(t)\bigr)\right].
\end{equation}
In particular, if $U^{(0)}, U^{(1)}$ have stationary increments with $U^{(\ell)}(0) = 0$ and $v_0 \le v_1$ on $\R$, then $\cH_{U^{(0)}}(T) \le \cH_{U^{(1)}}(T)$, $\cH_{U^{(0)}}^\delta \le \cH_{U^{(1)}}^\delta$, and $\cH_{U^{(0)}} \le \cH_{U^{(1)}}$ for all $T, \delta > 0$.
\end{lemma}

\begin{proof}
By continuity of sample paths and monotone convergence over a countable dense subset of the graph $\{(t, f(t)) : t \in K\}$, it suffices to prove \eqref{eq:slepian-exp-concl} on a finite set $\{t_1, \dots, t_n\} \subset K$. Take independent $\mathbf{U}^{(0)}, \mathbf{U}^{(1)}$ with covariances $\boldsymbol{\Sigma}^{(0)}, \boldsymbol{\Sigma}^{(1)}$, set $\mathbf{U}(\vartheta) \triangleq \sqrt{1-\vartheta}\,\mathbf{U}^{(0)} + \sqrt{\vartheta}\,\mathbf{U}^{(1)}$, $v_i(\vartheta) \triangleq \Sigma_{ii}(\vartheta)$, and $Y_i(\vartheta) \triangleq \sqrt{2}\,U_i(\vartheta) - v_i(\vartheta) - f(t_i)$. For $p > 1$, let $\Psi_p(\mathbf{y}) \triangleq (\sum_{i=1}^n e^{p y_i})^{1/p}$ and $q_i(\mathbf{y}) \triangleq e^{p y_i}/\sum_k e^{p y_k}$. Since $\partial_i \Psi_p = \Psi_p q_i$ and $\partial_{ij}\Psi_p = \Psi_p(p q_i\delta_{ij} + (1-p)q_i q_j)$, Gaussian integration by parts gives
\[
\frac{\dd}{\dd\vartheta}\EE[\Psi_p(\mathbf{Y}(\vartheta))]
= \frac{p-1}{2}\,\EE\!\left[\Psi_p\sum_{i,j} q_i q_j\bigl(\Sigma_{ii}' + \Sigma_{jj}' - 2\Sigma_{ij}'\bigr)\right] \ge 0,
\]
because $\Sigma_{ii}' + \Sigma_{jj}' - 2\Sigma_{ij}' = \EE[(U_i^{(1)} - U_j^{(1)})^2] - \EE[(U_i^{(0)} - U_j^{(0)})^2] \ge 0$. Letting $p \to \infty$ by dominated convergence proves \eqref{eq:slepian-exp-concl}, and letting $T \to \infty$ yields the Pickands constant inequalities.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:monotone}]
With $u = \delta^\alpha$, self-similarity gives
\[
\Lambda(\alpha, u) = \lim_{n\to\infty} \frac{1}{n}\,\EE\!\left[\max_{0\le k\le n}\exp\bigl(\sqrt{2u}\,B_\alpha(k) - u k^\alpha\bigr)\right].
\]
For distinct integers, $|i - j| \ge 1$, so the variogram $u|i - j|^\alpha$ is nondecreasing in $\alpha$ and $u$, yielding monotonicity by Lemma~\ref{lem:slepian-exp}. Taking $u = \delta_0^{\alpha_0}$ and $\delta = u^{1/\alpha} = \delta_0^{\alpha_0/\alpha}$ gives
\[
\cH_\alpha \ge \cH_\alpha^\delta = \frac{\Lambda(\alpha, u)}{\delta} \ge \frac{\Lambda(\alpha_0, u)}{\delta} = \delta_0^{1-\alpha_0/\alpha}\cH_{\alpha_0}^{\delta_0}. \qedhere
\]
\end{proof}

For $\alpha \in \oointerval{1}{2}$ and $\gamma > 0$, Young's inequality with exponents $(2-\alpha)^{-1}$ and $(\alpha-1)^{-1}$ gives
\begin{equation}\label{eq:young-variogram}
|h|^\alpha \le \lambda|h| + \mu h^2, \qquad \lambda \triangleq (2 - \alpha)\gamma^{\alpha - 1},\quad \mu \triangleq (\alpha - 1)\gamma^{-(2 - \alpha)},
\end{equation}
which is the variogram of $W_{\lambda, \mu}(t) \triangleq \sqrt{\lambda}\,B_1(t) + \sqrt{\mu}\,t Z_0$.

\begin{proposition}[Exact Pickands constant and Wills bound for $W_{\lambda, \mu}$]\label{prop:W-exact}
For $\lambda, \mu > 0$ and $\kappa \triangleq \sqrt{\mu}/\lambda$, every $T > 0$ satisfies $\cH_{W_{\lambda,\mu}}(T) \le \sqrt{\mu/\pi}\,T\,F(\kappa) + \EE[e^{M_+(\kappa)}]$, and $\cH_{W_{\lambda,\mu}} = \sqrt{\mu/\pi}\,F(\kappa)$.
\end{proposition}

\begin{proof}
Conditioning on $Z_0 = \sqrt{2\mu}\,s_0$ and completing the square ($\sqrt{2\mu}\,tz - \mu t^2 = \mu s_0^2 - \mu(t - s_0)^2$, cancelling $e^{-\mu s_0^2}$) yields
\begin{equation}\label{eq:HW-completed-square}
\cH_{W_{\lambda, \mu}}(T) = \sqrt{\frac{\mu}{\pi}} \int_{-\infty}^\infty \EE\!\left[\sup_{t \in [0, T]} \exp\!\bigl(\sqrt{2\lambda}\,B_1(t) - \lambda t - \mu(t - s_0)^2\bigr)\right]\dd s_0.
\end{equation}
For $s_0 \in \oointerval{0}{T}$, tilting by $L_{s_0} = \exp(\sqrt{2\lambda}\,B_1(s_0) - \lambda s_0)$ turns the forward and backward Brownian increments around $s_0$ into independent standard Brownian motions with drift $-\lambda u$; Brownian scaling $u \mapsto u/\lambda$ makes the integrand equal $\EE[\exp(\max(M_+(\kappa; \lambda(T-s_0)), M_-(\kappa; \lambda s_0)))] \uparrow F(\kappa)$ as $T \to \infty$ (with $F(\kappa) < \infty$ by Proposition~\ref{prop:F-elem}). For $s_0 \le 0$ (putting $y = -s_0 \ge 0$), $(t + y)^2 \ge t^2 + y^2$ bounds the integrand by $e^{-\mu y^2}\EE[e^{M_+(\kappa)}]$, integrating to $\frac12\EE[e^{M_+(\kappa)}]$; by tilting at $T$, the region $s_0 \ge T$ contributes at most $\frac12\EE[e^{M_+(\kappa)}]$. Summing gives the finite-$T$ bound, and dividing by $T \to \infty$ gives $\cH_{W_{\lambda,\mu}} = \sqrt{\mu/\pi}\,F(\kappa)$.
\end{proof}

\section{Parabolic Brownian Suprema: Airy and Elementary Bounds}\label{sec:parabolic-airy}

We analyze the survival function $S_\kappa(x, b) \triangleq \PP(\sup_{u\ge 0}(\sqrt{2}\,B_1(u) - bu - \kappa^2 u^2) < x)$ for arbitrary $b \in \R$ and $x \ge 0$ (noting $G_\kappa(x) = 1 - S_\kappa(x, 1)$) in one unified Airy derivation, yielding both \eqref{eq:G-contour}--\eqref{eq:G-airy-series} and Theorem~\ref{thm:F-formula}.

\begin{lemma}[Airy representation and survival slope near the origin]\label{lem:slope-origin}
Let $\kappa > 0$, $b \in \R$, and $q \triangleq b/(2\kappa^{2/3})$. For every $x > 0$,
\begin{align}
1 - S_\kappa(x, b) &= \frac{e^{-bx/2}}{\pi}\int_0^\infty \RePart\!\left[\cJ(q^2 + iw; q)\,\frac{\Ai(q^2 + \kappa^{2/3} x + iw)}{\Ai(q^2 + iw)}\right]\dd w \label{eq:S-contour}\\
&= e^{-bx/2}\!\left[\frac{\Ai(q^2 + \kappa^{2/3} x)}{\Ai(q^2)} + \sum_{k=1}^\infty \cR(a_k; q)\,\frac{\Ai(a_k + \kappa^{2/3} x)}{\Ai'(a_k)}\right], \label{eq:S-airy}
\end{align}
where the series converges absolutely and uniformly on $\cointerval{0}{\infty}$ with $|\cR(a_k; q)| \le 2|q||a_k|^{-3} + 2|a_k|^{-4}$. As $x \downarrow 0$, $S_\kappa(x, b)/x$ converges to the continuous function
\begin{equation}\label{eq:g-airy}
g_\kappa(b) \triangleq \frac{b}{2} - \kappa^{2/3}\left[\frac{\Ai'(q^2)}{\Ai(q^2)} + \sum_{k=1}^\infty \cR(a_k; q)\right],
\end{equation}
and for all $x \ge 0$, $S_\kappa(x, b) \le (\frac1{\sqrt\pi} + b^+ + \kappa^2)x$ with $b^+ \triangleq \max(b, 0)$.
\end{lemma}

\begin{proof}
Rescaling $t = 2u$ ($W(t) \triangleq \sqrt{2}\,B_1(t/2)$, $\beta_\kappa \triangleq \kappa^2/4$) gives $1 - S_\kappa(x, b) = \PP(\tau < \infty)$ where $\tau \triangleq \inf\{t \ge 0 : W(t) - \frac b2 t = x + \beta_\kappa t^2\}$. Under the Girsanov measure $Q$ with $\frac{\dd Q}{\dd\PP}|_{\mathcal{F}_t} = \exp(\frac b2 W(t) - \frac{b^2}{8}t)$, $\widetilde{W}(t) \triangleq W(t) - \frac b2 t$ is a standard Brownian motion; optional stopping on $\Lambda_t = \exp(-\frac b2\widetilde{W}(t) - \frac{b^2}{8}t)$ and monotone convergence give
\[
1 - S_\kappa(x, b) = e^{-bx/2}\int_0^\infty e^{-\frac b2 \beta_\kappa t^2 - \frac{b^2}{8}t}\,f_{\tau_0}(t)\dd t,
\]
where $f_{\tau_0}$ is the hitting-time density of $x + \beta_\kappa t^2$ for $\widetilde{W}$. Substituting the Salminen--Groeneboom contour formula \cite{Salminen1988, Groeneboom1989}, \cite[Lemma~3.2 and Remark~3.3]{JansonLouchardMartinLof2010},
\[
f_{\tau_0}(t) = \frac{c_\kappa}{2\pi i}\int_{c_{\mathrm{Br}}-i\infty}^{c_{\mathrm{Br}}+i\infty} e^{c_\kappa z t - \frac23\beta_\kappa^2 t^3}\,\frac{\Ai(z + \kappa^{2/3} x)}{\Ai(z)}\dd z \qquad (c_\kappa \triangleq \tfrac12\kappa^{4/3},\; c_{\mathrm{Br}} > a_1),
\]
putting $s = c_\kappa t$ and $c_{\mathrm{Br}} = q^2 \ge 0 > a_1$, and applying Fubini's theorem (justified since $|\Ai(q^2 + \kappa^{2/3}x + iw)/\Ai(q^2 + iw)| = O(e^{-c_{\mathrm{Ai}}\kappa^{2/3}x|w|^{1/2}})$ \cite[Lemma~A.1]{JansonLouchardMartinLof2010}) with conjugate symmetry yields \eqref{eq:S-contour}.

Deforming $\RePart(z) = q^2$ to the Hankel contour $\Gamma$ of \cite[Section~3]{JansonLouchardMartinLof2010} (passing through $x_{\mathrm{H}} \in \oointerval{a_1}{0}$), integrating \eqref{eq:def-cJ} by parts once gives $\cJ(z; q) = (q^2 - z)^{-1} + \cR(z; q)$ with
\[
\cR(z; q) = -\frac{1}{q^2 - z}\int_0^\infty (2qs + s^2)e^{(z - q^2)s - qs^2 - s^3/3}\dd s.
\]
Closing the $(q^2 - z)^{-1}$ term on the right picks up the pole at $z = q^2$, giving $\Ai(q^2 + \kappa^{2/3}x)/\Ai(q^2)$. Closing the $\cR$ term on the left along arcs $R_N = (\frac32\pi N)^{2/3}$ (where $|\cR(z; q)| = O(|q^2 - z|^{-3})$ and $|\Ai(z+\kappa^{2/3}x)/\Ai(z)| = O(1)$ \cite[Lemma~A.2]{JansonLouchardMartinLof2010}) sums the residues at $z = a_k$ and proves \eqref{eq:S-airy}. Since $q^2 + qs + s^2/3 \ge 0$, we obtain $|\cR(a_k; q)| \le |a_k|^{-1}\int_0^\infty (2|q|s + s^2)e^{-|a_k|s}\dd s = 2|q||a_k|^{-3} + 2|a_k|^{-4}$. Because $\Ai'(y)^2 - y\Ai(y)^2$ is nonincreasing, $|\Ai'(y)| \le |\Ai'(a_k)|$ for all $y \ge a_k$, justifying term-by-term differentiation of \eqref{eq:S-airy} at $x = 0$ and proving \eqref{eq:g-airy} and continuity of $g_\kappa$. Finally, on $[0, 1]$, $bu + \kappa^2 u^2 \le c u$ ($c = b^+ + \kappa^2$), so the reflection principle gives $S_\kappa(x, b) \le \Phi((x+c)/\sqrt2) - e^{-cx}\Phi((c-x)/\sqrt2) \le (\frac1{\sqrt\pi} + c)x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F-formula}]
Take $\lambda = 1, \mu = \kappa^2$ in Proposition~\ref{prop:W-exact} so $\cH_W = \kappa F(\kappa)/\sqrt\pi$ for $W(t) = B_1(t) + \kappa t Z$ ($Z \sim \mathcal{N}(0, 1)$) and $X(t) = \sqrt2 W(t) - t - \kappa^2 t^2$. By tilting at $\delta > 0$, $\cH_W(T+\delta) - \cH_W(T) = \EE[(\sup_{[0,\delta]} e^X - \sup_{[\delta, T+\delta]} e^X)_+]$; Ces\`aro averaging yields
\[
\cH_W = \frac1\delta\,\EE\Bigl[\Bigl(\sup_{[0,\delta]} e^X - \sup_{[\delta, \infty[} e^X\Bigr)_+\Bigr] \qquad (\delta > 0).
\]
Conditioning on $Z = z$, we have $X(t) = \sqrt2 B_1(t) - b_0 t - \kappa^2 t^2$ ($b_0 = 1 - \sqrt2\kappa z$) and $X(\delta+u) - X(\delta)$ has drift $-b_\delta u - \kappa^2 u^2$ ($b_\delta = b_0 + 2\kappa^2\delta$) independently of $(X(t))_{0\le t\le\delta}$. With $R \triangleq \max_{[0,\delta]} X - X(\delta)$, the conditional expectation equals $D_\delta(z) \triangleq \delta^{-1}\EE[e^{X(\delta)}\int_0^R e^r S_\kappa(r, b_\delta)\dd r \mid Z = z]$. As $\delta \downarrow 0$, $R/\sqrt\delta \Rightarrow \sqrt2|N|$ ($\EE[R^2]/\delta \to 2$), while $S_\kappa(r, b_\delta)/r \to g_\kappa(b_0)$ by monotonicity and continuity, and the linear bound of Lemma~\ref{lem:slope-origin} provides an integrable dominating function in $z$. Dominated convergence gives $\cH_W = \EE[g_\kappa(1 - \sqrt2\kappa Z)]$. Since $1 - \sqrt2\kappa Z \stackrel{d}{=} 2\kappa^{2/3} Q$, \eqref{eq:g-airy} gives \eqref{eq:F-formula}, and Fubini with $\EE[e^{-s Q^2 - s^2 Q}] = (1 + 2\sigma^2 s)^{-1/2}\exp(-(m^2 s + ms^2 - \frac12\sigma^2 s^4)/(1 + 2\sigma^2 s))$ ($\sigma^2 = \frac12\kappa^{2/3}$) gives \eqref{eq:F-gauss}.
\end{proof}

\begin{remark}[Certified evaluation]\label{rem:airy-evaluation}
Sturm comparison gives $|a_{k+1}|^{3/2} - |a_k|^{3/2} \ge \mathsf{c} \triangleq \frac{3\pi}{2}(1 + \pi|a_K|^{-3/2})^{-1/2}$ for $k \ge K$, bounding $\sum_{k>K}|a_k|^{-3} \le (\mathsf{c}|a_K|^{3/2})^{-1}$ and $\sum_{k>K}|a_k|^{-4} \le (\mathsf{c}|a_K|^{5/2})^{-1}$. For $x \ge 1$, the Riccati equation $w' = w^2 - x$ for $w = -\Ai'/\Ai$ implies $\sqrt{x} + \frac{1}{4x} - \frac{5}{32}x^{-5/2} \le w(x) \le \sqrt{x} + \frac{1}{4x}$, which replaces the Airy ratio for large $|q|$. The remaining one-dimensional integrals are enclosed in ball arithmetic ($K = 1500$).
\end{remark}

\begin{proposition}[Elementary linear-tangent upper bounds]\label{prop:F-elem}
For $\kappa > 0$ and $x > 0$, with $\zeta_\kappa(x) \triangleq \sqrt{1 + 12\kappa^2 x}$,
\begin{equation}\label{eq:G-pw-ub}
G_\kappa(x) \le U_\kappa(x) \triangleq \exp\!\left(-\frac{(\zeta_\kappa(x) - 1)(\zeta_\kappa(x) + 2)^2}{54\kappa^2}\right),
\end{equation}
and consequently $F(\kappa) \le F_{\mathrm{pw}}(\kappa) \le F_{\mathrm{elem}}(\kappa)$.
\end{proposition}

\begin{proof}
For any $b > 0$, $-\kappa^2 u^2 \le -bu + b^2/(4\kappa^2)$ gives $M_+(\kappa) \le \frac{b^2}{4\kappa^2} + \xi_b$ with $\xi_b \triangleq \sup_{u\ge 0}(\sqrt2 B_1(u) - (1+b)u) \sim \mathrm{Exp}(1+b)$. Hence $G_\kappa(x) \le \exp(-(1+b)(x - b^2/(4\kappa^2)))$ for $0 < b \le 2\kappa\sqrt{x}$; maximizing the exponent at $b^*(x) = (\zeta_\kappa(x) - 1)/3$ yields \eqref{eq:G-pw-ub}. Substituting into \eqref{eq:def-Fkappa} (since $t \mapsto 2t - t^2$ increases on $[0, 1]$) with $u = \zeta_\kappa(x) - 1$ gives $F(\kappa) \le F_{\mathrm{pw}}(\kappa)$. Keeping $b$ fixed yields $F_{\mathrm{pw}}(\kappa) \le e^{b^2/(4\kappa^2)}\EE[e^{\max(\xi_b, \xi_b')}] = e^{b^2/(4\kappa^2)}(1 + \frac{2}{b} - \frac{1}{1+2b})$, and taking $\inf_{b>0}$ gives $F_{\mathrm{elem}}(\kappa)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ub-main}]
Parts~(a)--(b) and \eqref{eq:ub-HT-Hdelta} follow from \eqref{eq:young-variogram}, Lemma~\ref{lem:slepian-exp}, Proposition~\ref{prop:W-exact}, Lemma~\ref{lem:slope-origin} at $b = 1$, and Proposition~\ref{prop:F-elem}, rewriting $\sqrt{\mu/\pi} = \sqrt{(\alpha-1)/\pi}((2-\alpha)\kappa/\sqrt{\alpha-1})^{(2-\alpha)/\alpha}$.

For $\alpha = 1 + \eta \downarrow 1$, setting $\gamma = 1$ gives $\kappa = \sqrt{\eta}/(1-\eta) \downarrow 0$ and $\sqrt{\mu/\pi} = (1-\eta)\kappa/\sqrt{\pi}$. Substituting $w = u/(6\kappa)$ in \eqref{eq:def-Fpw} gives $\kappa F_{\mathrm{pw}}(\kappa) \to 2\int_0^\infty e^{-w^2}\dd w = \sqrt{\pi}$ by dominated convergence, so $\overline{\cH}_\alpha^{\mathrm{Airy}}, \overline{\cH}_\alpha^{\mathrm{pw}} \to 1 = \cH_1$ (by continuity of $\cH_\alpha$ \cite{Debicki2006}). For $\overline{\cH}_\alpha^{\mathrm{elem}}$, writing $b = s\kappa$ gives $\kappa F_{\mathrm{elem}}(\kappa) = \inf_{s>0} e^{s^2/4}(\frac{2}{s} + \frac{2s\kappa^2}{1+2s\kappa}) \ge \sqrt{2e}$ (attained as $\kappa \downarrow 0$ at $s = \sqrt{2}$), while $F_{\mathrm{elem}}(\kappa) \ge 1$; minimizing $\kappa^{q_\eta}\max(1, \sqrt{2e}/\kappa)$ ($q_\eta = (1-\eta)/(1+\eta)$) gives $\lim_{\alpha\downarrow 1}\overline{\cH}_\alpha^{\mathrm{elem}} = \sqrt{2e/\pi}$.

For $\varepsilon = 2 - \alpha \downarrow 0$, choosing $\gamma = \sqrt\varepsilon$ yields $\sqrt{\mu} = 1 + \frac\varepsilon4\log\frac1\varepsilon - \frac\varepsilon2 + O(\varepsilon^2\log^2\frac1\varepsilon)$ and $\kappa^{-2/3} = \varepsilon(1 + O(\varepsilon\log\frac1\varepsilon))$. Picking $b = 4^{1/3}\kappa^{2/3}$ in \eqref{eq:def-Felem} gives $F_{\mathrm{elem}}(\kappa) \le e^{4^{-1/3}\kappa^{-2/3}}(1 + 2\cdot 4^{-1/3}\kappa^{-2/3}) = 1 + 3\cdot 4^{-1/3}\varepsilon + O(\varepsilon^2\log\frac1\varepsilon)$, yielding \eqref{eq:ub-log-rate} and the limit $\cH_2 = 1/\sqrt\pi$.
\end{proof}

\section{Discrete Telescoping and Hunter--Worsley Lower Bounds}\label{sec:hw-lower}

\begin{proposition}[Exact discrete telescoping identity]\label{prop:telescoping}
For every $\alpha \in \ocinterval{0}{2}$ and $\delta > 0$,
\begin{equation}\label{eq:telescoping}
\cH_\alpha \ge \cH_\alpha^\delta = \frac{1}{\delta}\,\EE\!\left[\left(1 - \sup_{m \ge 1} e^{X_\alpha(m\delta)}\right)_{\!+}\right] = \frac{1}{\delta}\!\left(1 - \EE\!\left[\sup_{m \ge 1} \min\bigl(1, e^{X_\alpha(m\delta)}\bigr)\right]\right).
\end{equation}
\end{proposition}

\begin{proof}
Set $M_N^\delta \triangleq \max_{0\le k\le N} e^{X_\alpha(k\delta)}$ and $\widetilde{M}_N^\delta \triangleq \max_{1\le k\le N} e^{X_\alpha(k\delta)}$. Since $X_\alpha(0) = 0$, $\EE[M_N^\delta] = \EE[\widetilde{M}_N^\delta] + \EE[(1 - \widetilde{M}_N^\delta)_+]$. Under the tilted measure $\dd\widetilde{\PP}_\delta \triangleq e^{X_\alpha(\delta)}\dd\PP$, Cameron--Martin shifts $(B_\alpha((m+1)\delta) - B_\alpha(\delta))_{m\ge 0}$ by $\frac{1}{\sqrt2}(((m+1)\delta)^\alpha - \delta^\alpha - (m\delta)^\alpha)$, so
\begin{equation}\label{eq:tilt-shift-invariance}
\bigl(X_\alpha((m+1)\delta) - X_\alpha(\delta)\bigr)_{m \ge 0} \stackrel{d}{=} \bigl(X_\alpha(m\delta)\bigr)_{m \ge 0}.
\end{equation}
Thus $\EE[\widetilde{M}_N^\delta] = \EE[M_{N-1}^\delta]$, giving $\EE[M_N^\delta] = 1 + \sum_{n=1}^N \EE[(1 - \widetilde{M}_n^\delta)_+]$. Dividing by $N\delta$ and taking the Ces\`aro limit via dominated convergence proves \eqref{eq:telescoping}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lb-hw}]
Telescoping $\overline{A}_K \triangleq \max_{1\le j\le K} A_j = A_1 + \sum_{m=2}^K (A_m - \overline{A}_{m-1})_+$, bounding $(A_m - \overline{A}_{m-1})_+ \le (A_m - \max_{j\in J_m} A_j)_+$ for $2 \le m \le N$ (Hunter--Worsley \cite{Hunter1976, Worsley1982}) and $\le A_m$ for $m > N$, and letting $K \to \infty$ gives
\[
\EE\!\left[\sup_{m\ge 1} A_m\right] \le \EE[A_1] + \sum_{m=2}^N \EE\!\left[\Bigl(A_m - \max_{j \in J_m} A_j\Bigr)_{\!+}\right] + \sum_{m=N+1}^\infty \EE[A_m].
\]
Direct Gaussian integration yields $\EE[\min(1, e^{X_\alpha(t)})] = 2\bar{\Phi}(t^{\alpha/2}/\sqrt2)$, so $1 - \EE[A_1] = 2\Phi(\delta^{\alpha/2}/\sqrt2) - 1$ and $\sum_{m>N}\EE[A_m] \le \delta R_{N,\delta}(\alpha)$. Substituting into Proposition~\ref{prop:telescoping} yields \eqref{eq:lb-hw-general}. Part~(a) is proved in Section~\ref{subsec:orthant}; (b) is immediate. For (c), at $\alpha = 2$, $X_2((m-1)\delta) < 0$ implies $X_2(m\delta) < X_2((m-1)\delta)$, so $(A_m - \max_{j\in J_m} A_j)_+ = 0$ a.s.\ whenever $m - 1 \in J_m$, recovering $\cH_2^\delta = \delta^{-1}(2\Phi(\delta/\sqrt2) - 1) \to 1/\sqrt\pi$.
\end{proof}

\subsection{Reduction to orthant probabilities}\label{subsec:orthant}

For finite $S \subset \Z$, put $Q(S) \triangleq \EE[\min_{j\in S} e^{X_\alpha(j\delta)}]$. Splitting by the a.s.\ unique minimizer $a \in S$ and tilting by $e^{X_\alpha(a\delta)}$ via \eqref{eq:tilt-shift-invariance} yields
\begin{equation}\label{eq:spectral-minimum}
Q(S) = \sum_{a \in S} \PP\bigl(X_\alpha((j - a)\delta) \ge 0 \text{ for all } j \in S\setminus\{a\}\bigr).
\end{equation}
Thus $\EE[(A_m - A_j)_+] = Q(\{0, m\}) - Q(\{0, j, m\})$ and $\EE[(A_m - \max(A_j, A_k))_+] = Q(\{0, m\}) - Q(\{0, j, m\}) - Q(\{0, k, m\}) + Q(\{0, j, k, m\})$ ($1 \le j < k < m$), proving Theorem~\ref{thm:lb-hw}(a). The standardized thresholds and correlations are $h_i = -|d_i\delta|^{\alpha/2}/\sqrt2$ and $r_{ij} = (|d_i|^\alpha + |d_j|^\alpha - |d_i - d_j|^\alpha)/(2|d_i d_j|^{\alpha/2})$ ($d_i = j_i - a$). By Plackett's identity \cite{Plackett1954}, every trivariate orthant probability reduces to one-dimensional integrals (integrating $\phi_2(h_i, h_j; r_{ij})\,\PP(Z_k \le h_k \mid Z_i=h_i, Z_j=h_j)$ along $r_{ij}$ from $r_{ik}r_{jk}$ to $r_{ij}$), and integration by parts evaluates the tail remainder explicitly ($A = N\delta$, $z = A^\alpha/4$):
\[
R_{N, \delta}(\alpha) = \frac{1}{\delta^2}\left[\frac{4^{1/\alpha}}{\sqrt\pi}\,\Gamma\!\left(\frac12 + \frac1\alpha, z\right) - A\operatorname{erfc}(\sqrt{z})\right].
\]
Certified evaluations use 100-bit Arb ball arithmetic with truncation bounds $\bar\Phi(12)$ included and all lower bounds rounded down.

\subsection{Closed-form bound, explicit near-two constants, and the interval \texorpdfstring{$\cointerval{1.76}{2}$}{[1.76, 2[}}

\begin{proof}[Proof of Theorem~\ref{thm:closed}]
Letting $N \to \infty$ in Theorem~\ref{thm:lb-hw} with $J_{k+1} = \{k\}$ and tilting at site $k\delta$ via \eqref{eq:tilt-shift-invariance} yields
\[
\EE[(A_{k+1} - A_k)_+] \le \EE\bigl[(e^{X_\alpha(\delta)} - 1)_+\ind{X_\alpha(-k\delta) > 0}\bigr].
\]
With $\delta^\alpha = 2a^2$, write $X_\alpha(\delta) = 2a G - 2a^2$ and $X_\alpha(-k\delta) = 2a k^{\alpha/2} G' - 2a^2 k^\alpha$, where $G, G' \sim \mathcal{N}(0, 1)$ have correlation $-\rho_k \in \oointerval{-1}{0}$. Writing $G' = -\rho_k G + \sqrt{1 - \rho_k^2}\,N$ ($N \perp G$) and $G = a + y$ ($y \ge 0$), we have $(e^{2ay} - 1)\phi(a+y) = 2\sinh(ay)e^{-y^2/2}\phi(a) \le 2ay\,\phi(a)$ (since $\sinh x \le x e^{x^2/6}$ and $a \le 1$). Integrating over $y \ge 0$ gives $\EE[(A_{k+1} - A_k)_+] \le 2a\phi(a)\frac{1-\rho_k^2}{\rho_k^2}\int_0^\infty z\bar\Phi(c_k + z)\dd z = 2a\phi(a)\frac{1-\rho_k^2}{\rho_k^2}\Psi(c_k)$, proving \eqref{eq:closed-lower}. Using $\bar\Phi(c+z) \le \phi(c)e^{-cz}/c$ yields $\Psi(c) \le \phi(c)/c^3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:near-two}]
Let $\varepsilon_0 = 0.03$, $0 < \varepsilon \le \varepsilon_0$, and $\alpha = 2 - \varepsilon$.

\emph{Lower bound.} Set $a^2 = \varepsilon/2$ ($\delta = \varepsilon^{1/\alpha}$) in Theorem~\ref{thm:closed}, and let $T$ be the sum in \eqref{eq:closed-lower}. Using $2\Phi(a) - 1 \ge 2a\phi(0)(1 - a^2/6)$, $\phi(a) \le \phi(0)$, and $\varepsilon^{1/2-1/\alpha} \ge 1 + \frac\varepsilon4\log\frac1\varepsilon$, we get $\sqrt\pi\,\cH_\alpha \ge (1 + \frac\varepsilon4\log\frac1\varepsilon)(1 - \frac\varepsilon{12} - T)$. With $t = \alpha/2$, concavity of $s \mapsto (1+k)^s - k^s - 1$ gives $1 - \rho_k \le \varepsilon r_k$, where $r_k \triangleq \frac12((k+1)\log(k+1) - k\log k)(1 + (1 + k^{\varepsilon_0/2})/(2k))$, so the $k$th summand is at most $\varepsilon\tau_k$ with $\tau_k \triangleq \frac{2r_k}{(1 - \varepsilon_0 r_k)^2}\Psi((k^{1-\varepsilon_0/2} + 1 - \varepsilon_0 r_k)/(2\sqrt{r_k}))$. Ball arithmetic gives $\sum_{k=1}^{99}\tau_k \le 0.28151$, while for $k \ge 100$ we have $r_k \le \log k$, $c_k^2 \ge k$, and $\rho_k \ge 0.48\,k^{-0.015}$, so the tail is $< 10^{-20}\varepsilon$. Hence $T \le 0.2816\,\varepsilon$, giving $\sqrt\pi\,\cH_\alpha \ge (1 + \frac\varepsilon4\log\frac1\varepsilon)(1 - 0.3650\varepsilon) \ge 1 + \frac\varepsilon4\log\frac1\varepsilon - 0.38\,\varepsilon$.

\emph{Upper bound.} Take $\gamma = C\sqrt\varepsilon$ ($C^{2/3} = 0.6$) in Theorem~\ref{thm:ub-main}, so $\sqrt\pi\,\cH_\alpha \le \sqrt\mu\,F(\kappa)$. Then $\sqrt\mu \le \exp(\frac\varepsilon4\log\frac1\varepsilon - \frac\varepsilon2 - \frac\varepsilon2\log C)$, and $s \triangleq \kappa^{-2/3} = 0.6\,\varepsilon\theta(\varepsilon)$ with $\theta(\varepsilon) = (1-\varepsilon)^{-1/3}(C\sqrt\varepsilon)^{-\varepsilon/3} \le \theta_0 \triangleq \theta(\varepsilon_0)$. By the scaling in Proposition~\ref{prop:airy-log-refinement}, $F(\kappa) \le \EE[e^{s Z_0}] \le 1 + s A + s^2 m_2$, where $Z_0 = \sup_{v\in\R}(\sqrt2 B_1(v) - v^2)$ has $\EE[Z_0] = A = 2^{1/3}\times 0.99619\ldots$ \cite[Eq.~(2.5)]{JansonLouchardMartinLof2010}, $\PP(Z_0 > x) \le 2 e^{-4x^{3/2}/(3\sqrt3)}$, and $m_2 \triangleq \frac12\EE[Z_0^2 e^{0.6\varepsilon_0\theta_0 Z_0}] \le 1.598$. Writing $\sqrt\mu\,F(\kappa) \le e^{w(\varepsilon)} \le 1 + w(\varepsilon) + \frac12 w(\varepsilon)^2 e^{w(\varepsilon)}$ with $w(\varepsilon) = \varepsilon(\frac14\log\frac1\varepsilon + d)$, $d \triangleq 0.6\theta_0 A + 0.36\varepsilon_0\theta_0^2 m_2 - \frac12 - \frac12\log C$, ball arithmetic bounds $d + w(\varepsilon_0)^2 e^{w(\varepsilon_0)}/(2\varepsilon_0) \le 0.71999 < 0.72$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:nonasymp-disproof}]
\emph{Case $\alpha \ge 1.9749$.} With $\varepsilon = 2 - \alpha \le 0.0251$ and $h = 1/\alpha - \frac12$, convexity of $\log\Gamma$ ($\psi(\frac12) = -1.9635\ldots$) gives $\sqrt\pi/\Gamma(1/\alpha) \le e^{-\psi(1/2)h} \le 1 + 0.506\,\varepsilon$, which is strictly below Theorem~\ref{cor:near-two} since $\frac14\log(1/0.0251) > 0.92 > 0.886$.

\emph{Case $1.76 \le \alpha \le 1.9749$.} Table~\ref{tab:certificates} lists nodes $1.76 = \alpha_0 < \cdots < \alpha_{17} = 1.9749$, meshes $\delta_i \le 0.115$, and certified lower bounds $\ell_i \le \cH_{\alpha_i}^{\delta_i}$ from Theorem~\ref{thm:lb-hw} ($J_2 = \{1\}$, $J_m = \{1, m-1\}$ for $m \ge 3$). By Proposition~\ref{prop:monotone}, on $[\alpha_i, \alpha_{i+1}]$, $\cH_\alpha\Gamma(1/\alpha) \ge f_i(\alpha) \triangleq \ell_i\delta_i^{1-\alpha_i/\alpha}\Gamma(1/\alpha)$, whose log-derivative $(\alpha_i\log\delta_i - \psi(1/\alpha))/\alpha^2 < 0$ (since $1.76\log 0.115 < -3.8 < \psi(\frac12)$). Thus $f_i$ decreases, and verifying $f_i(\alpha_{i+1}) > 1$ in every row of Table~\ref{tab:certificates} (Figure~\ref{fig:gamma-margin}) completes the proof.
\end{proof}

\begin{figure}[!ht]
\centering
\includegraphics[width=.82\linewidth]{figures/gamma-margin.pdf}
\caption{Certified lower bounds on $\cH_\alpha - 1/\Gamma(1/\alpha)$ from Table~\ref{tab:certificates} transported via \eqref{eq:transport} (solid), and the closed-form bound \eqref{eq:closed-lower} near $\alpha = 2$ (dashed).}
\label{fig:gamma-margin}
\end{figure}

\begin{table}[!ht]
\centering\small
\caption{Interval-arithmetic certificates for $\cH_\alpha > 1/\Gamma(1/\alpha)$ on $[1.76, 1.9749]$ ($J_m = \{1, m-1\}$ up to $m = N$). The last two columns are rounded down and up, respectively.}
\label{tab:certificates}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$[\alpha_i,\alpha_{i+1}]$ & $\delta_i$ & $N$ & $\ell_i$ & $\ell_i\,\delta_i^{1-\alpha_i/\alpha_{i+1}}$ & $1/\Gamma(1/\alpha_{i+1})$ \\
\midrule
$[1.7600,1.7612]$ & $0.1150$ & $96$ & $0.638742$ & $0.637802$ & $0.637760$ \\
$[1.7612,1.7629]$ & $0.1145$ & $97$ & $0.638549$ & $0.637216$ & $0.637180$ \\
$[1.7629,1.7653]$ & $0.1139$ & $97$ & $0.638272$ & $0.636389$ & $0.636361$ \\
$[1.7653,1.7687]$ & $0.1130$ & $98$ & $0.637877$ & $0.635209$ & $0.635204$ \\
$[1.7687,1.7733]$ & $0.1117$ & $99$ & $0.637309$ & $0.633696$ & $0.633645$ \\
$[1.7733,1.7797]$ & $0.1100$ & $100$ & $0.636526$ & $0.631493$ & $0.631486$ \\
$[1.7797,1.7881]$ & $0.1076$ & $103$ & $0.635405$ & $0.628785$ & $0.628672$ \\
$[1.7881,1.7993]$ & $0.1045$ & $106$ & $0.633881$ & $0.625031$ & $0.624952$ \\
$[1.7993,1.8137]$ & $0.1003$ & $110$ & $0.631753$ & $0.620323$ & $0.620224$ \\
$[1.8137,1.8313]$ & $0.0945$ & $117$ & $0.628850$ & $0.614753$ & $0.614527$ \\
$[1.8313,1.8521]$ & $0.0875$ & $126$ & $0.625042$ & $0.608173$ & $0.607909$ \\
$[1.8521,1.8753]$ & $0.0794$ & $139$ & $0.620157$ & $0.601023$ & $0.600669$ \\
$[1.8753,1.9009]$ & $0.0724$ & $152$ & $0.614224$ & $0.592885$ & $0.592852$ \\
$[1.9009,1.9265]$ & $0.0647$ & $171$ & $0.606961$ & $0.585275$ & $0.585209$ \\
$[1.9265,1.9497]$ & $0.0570$ & $193$ & $0.598791$ & $0.578723$ & $0.578428$ \\
$[1.9497,1.9689]$ & $0.0501$ & $220$ & $0.590352$ & $0.573366$ & $0.572920$ \\
$[1.9689,1.9749]$ & $0.0405$ & $272$ & $0.582323$ & $0.576678$ & $0.571217$ \\
\bottomrule

\end{tabular}
\end{table}

\section{A Lower Bound Exact at \texorpdfstring{$\alpha=1$}{alpha=1} and \texorpdfstring{$\alpha=2$}{alpha=2}}\label{sec:2c-lower}

\begin{proof}[Proof of Theorem~\ref{thm:slope}]
Let $Z \sim \mathcal{N}(0, 1)$ and $\widetilde{B}_1$ be independent, and put $Y_m \triangleq \delta^{\alpha/2}(c_m Z + \widetilde{B}_1(v_m))$ ($m \ge 0$), noting $v_m$ is nondecreasing for all $m \ge 0$ and $\Var(Y_m) = (m\delta)^\alpha$. Since \eqref{eq:slope-condition} extends automatically to $k > M$ (where $c_k = c_M$ and the right-hand side increases with $k$ for $\alpha \ge 1$), $\Cov(Y_j, Y_k) = \delta^\alpha(j^\alpha + c_j(c_k - c_j)) \le \Cov(B_\alpha(j\delta), B_\alpha(k\delta))$ for all $1 \le j < k$. Slepian's inequality \cite{Slepian1962} on $\widetilde{X}_m \triangleq \sqrt2 Y_m - (m\delta)^\alpha$ integrated against $e^x\dd x$ on $\ocinterval{-\infty}{0}$ via Proposition~\ref{prop:telescoping} yields
\begin{equation}\label{eq:slope-slepian}
\cH_\alpha^\delta \ge \frac1\delta\,\EE\!\left[\Bigl(1 - \sup_{m \ge 1} e^{\widetilde{X}_m}\Bigr)_+\right].
\end{equation}
Conditioned on $Z = z$, $(\widetilde{X}_m)_{0\le m\le M} \stackrel{d}{=} (S_m(z))_{0\le m\le M}$, and the tail $\sup_{m > M}(\widetilde{X}_m - \widetilde{X}_M)$ is bounded above by the independent continuous Brownian supremum $\mathcal{E}_1 \sim \mathrm{Exp}(1)$, giving $\EE[(1 - e^{V(z)})_+] = \PP(\mathcal{E}_0 + V(z) \le 0) = p(z)$ and \eqref{eq:slope-bound}.
\end{proof}

\begin{remark}[Evaluation of the recursion]\label{rem:recursion}
Setting $V_M(y) = 1 - e^{-y}$ ($y \ge 0$) and $V_{m-1}(y) = \EE[V_m(y - \xi_m)\ind{y \ge \xi_m}]$ ($\xi_m = S_m(z) - S_{m-1}(z)$) gives $p(z) = \int_0^\infty e^{-y} V_0(-y)\dd y$. By Pr\'ekopa's theorem \cite{Prekopa1973}, each $V_m$ and $p$ are log-concave, so tangent lower bounds between grid nodes with outward-rounded Gaussian weights yield rigorous lower bounds in ball arithmetic for the weights and double precision ($N \le 600$ nodes, safety factors $1 - 10^{-12}$ per step and $1 - 10^{-10}$ on the $z$-integral, assuming $\le 4\cdot 2^{-53}$ relative error on $\exp, \log, \operatorname{expm1}$). Hypotheses \eqref{eq:slope-condition} are verified in ball arithmetic. This concerns only $1.05 \le \alpha \le 1.40$ in Tables~\ref{tab:known-values}--\ref{tab:comparison-12}, and does not enter Theorems~\ref{cor:nonasymp-disproof} or~\ref{cor:near-two}.
\end{remark}

\begin{lemma}[Exact Slepian constant for the capped linear slope]\label{lem:slepian-2c}
For every $\alpha \in [1, 2]$, $\alpha \ge 4(1 - 2^{1-\alpha})$ (strict for $\alpha < 2$), and $1 - x^\alpha - (1-x)^\alpha \ge 4(1 - 2^{1-\alpha})x(1-x)$ for all $x \in [0, 1]$.
\end{lemma}

\begin{proof}
The first inequality holds because $f(\alpha) = \alpha - 4 + 4\cdot 2^{1-\alpha}$ is strictly convex on $[1, 2]$ with $f(2) = 0$ and $f'(2) = 1 - 2\log 2 < 0$. For the second (trivial at $\alpha \in \{1, 2\}$), fix $\alpha \in \oointerval{1}{2}$ and set $g_\alpha(x) \triangleq 1 - x^\alpha - (1-x)^\alpha - 4(1 - 2^{1-\alpha})x(1-x)$. Then $g_\alpha(1-x) = g_\alpha(x)$, $g_\alpha(0) = g_\alpha(\frac12) = g_\alpha'(\frac12) = 0$, and $g_\alpha''(x) = 8(1 - 2^{1-\alpha}) - \alpha(\alpha-1)(x^{\alpha-2} + (1-x)^{\alpha-2})$ increases strictly on $\ocinterval{0}{1/2}$ from $-\infty$ to $g_\alpha''(\frac12) = 2^{3-\alpha}(2^\alpha - 2 - \alpha(\alpha-1)) > 0$ (as $2^\alpha - 2 - \alpha(\alpha-1)$ is strictly concave on $[1, 2]$ and vanishes at $1, 2$). Since $g_\alpha'(0^+) = \alpha - 4(1 - 2^{1-\alpha}) > 0$ and $g_\alpha'(\frac12) = 0$, $g_\alpha$ increases then decreases to $0$ on $[0, \frac12]$, so $g_\alpha \ge 0$ on $[0, 1]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lb-2c}]
Since $\rho_{\alpha, L}^2 L^{2-\alpha} = 2(1 - 2^{1-\alpha})$, $v'(t) = t^{\alpha-1}(\alpha - 2\rho_{\alpha,L}^2 t^{2-\alpha}) \ge 0$ on $\oointerval{0}{L}$ by Lemma~\ref{lem:slepian-2c}, and $v'(t) = \alpha t^{\alpha-1} > 0$ on $\oointerval{L}{\infty}$. For $0 \le s \le t$, the Slepian condition $c(s)(c(t) - c(s)) \le \frac12(t^\alpha - s^\alpha - (t-s)^\alpha)$ holds trivially for $s \ge L$, follows from Lemma~\ref{lem:slepian-2c} at $x = s/t$ for $t \le L$, and follows for $s < L < t$ from the case $t = L$ and monotonicity of $y \mapsto y^\alpha - (y-s)^\alpha$. Thus $c_m = \delta^{-\alpha/2} c(m\delta)$ satisfies Theorem~\ref{thm:slope} for every $M \ge \lceil L/\delta\rceil$, proving (a) and (b). For (c), at $\alpha = 1$, $\rho_{1, L} = 0$ gives $\underline{\cH}_1^{\mathrm{2C}}(\delta, L) = \cH_1^\delta \to 1$; at $\alpha = 2$, $\rho_{2, L} = 1$ gives $Y_{2, L}(t) = t Z_0$ on $[0, L]$, and letting $L \to \infty$ (by dominated convergence, bounding the tail by $\sqrt2 L Z_0 - L^2 + \mathcal{E}_1 \to -\infty$) and then $\delta \downarrow 0$ recovers $\cH_2 = 1/\sqrt\pi$.
\end{proof}

\section{Upper Bounds for \texorpdfstring{$\alpha \in \ocinterval{0}{1}$}{alpha in ]0, 1]}}\label{sec:alpha-le-1}

\begin{proof}[Proof of Proposition~\ref{prop:alpha-le-1}]
\emph{First inequality.} For $T_1, T_2 > 0$, $\max(M(T_1), e^{X_\alpha(T_1)}\widetilde{M}(T_2)) \le M(T_1) + e^{X_\alpha(T_1)}(\widetilde{M}(T_2) - 1)$ and tilting at $T_1$ (as in \eqref{eq:tilt-shift-invariance}) show subadditivity of $T \mapsto \cH_\alpha(T) - 1$, whence $\cH_\alpha = \inf_{T>0}(\cH_\alpha(T) - 1)/T$. Vitale's Wills inequality \cite[Theorem~1]{Vitale1996} and self-similarity give $\cH_\alpha(T) \le \exp(\sqrt2\,\mathfrak{m}_\alpha T^{\alpha/2})$; setting $x = \sqrt2\,\mathfrak{m}_\alpha T^{\alpha/2}$ yields the first bound in \eqref{eq:ub-vitale-sub}.

\emph{Second inequality.} Fix $m \ge 2$, partition $[0, 1]$ into $I_k = [\frac{k-1}{m}, \frac{k}{m}]$, and put $D_k \triangleq \sup_{t\in I_k}(B_\alpha(t) - B_\alpha(\frac12))$. Since $\EE[B_\alpha(\frac12)] = 0$, $\mathfrak{m}_\alpha = \EE[\max_{1\le k\le m} D_k]$ and $\EE[D_k] = m^{-\alpha/2}\mathfrak{m}_\alpha$ by stationary increments and self-similarity. On $I_k$, $\Var(B_\alpha(t) - B_\alpha(\frac12)) \le d_{k,m}^\alpha$, so Gaussian concentration \cite[Section~5.4]{BoucheronLugosiMassart2013} gives $\EE[e^{\theta(D_k - \EE[D_k])}] \le e^{\theta^2 d_{k,m}^\alpha/2}$ ($\theta > 0$). Applying Jensen's inequality to $\exp(\theta\max_k(D_k - \EE[D_k])) \le \sum_k \exp(\theta(D_k - \EE[D_k]))$ and optimizing over $\theta > 0$ and $m \ge 2$ proves the second bound in \eqref{eq:ub-vitale-sub}.
\end{proof}

\section{Interpolation by Brownian Bridges}\label{sec:bridge}

\begin{lemma}[Variogram of the interpolation]\label{lem:bridge-variogram}
Let $\overline{B}((k+r)\delta) \triangleq (1-r)B_\alpha(k\delta) + r B_\alpha((k+1)\delta) + \delta^{\alpha/2}\beta_k(r)$ ($k \ge 0$, $r \in [0, 1]$). Then $\overline{X}_{\alpha,\delta} = \sqrt2\,\overline{B} - \Var(\overline{B})$. For $s = (j+u)\delta \le t = (k+v)\delta$ ($u, v \in [0, 1]$), $\EE[(\overline{B}(t) - \overline{B}(s))^2]$ equals $\delta^\alpha|v - u|$ if $j = k$, and $\delta^\alpha\EE[|k + \Theta' - j - \Theta|^\alpha]$ if $j < k$ (with independent $\Theta \sim \mathrm{Bern}(u)$, $\Theta' \sim \mathrm{Bern}(v)$). This variogram is $\ge |t - s|^\alpha$ for $\alpha \in [1, 2]$ and $\le |t - s|^\alpha$ for $\alpha \in \ocinterval{0}{1}$.
\end{lemma}

\begin{proof}
Expanding $\EE[(\sum p_i B_\alpha(x_i) - \sum q_l B_\alpha(y_l))^2] = \sum p_i q_l|x_i - y_l|^\alpha - \frac12\sum p_i p_l|x_i - x_l|^\alpha - \frac12\sum q_i q_l|y_i - y_l|^\alpha$ for the weights $(1-u, u)$ and $(1-v, v)$ cancels the subtracted terms $-u(1-u)\delta^\alpha$ and $-v(1-v)\delta^\alpha$ against the independent bridge variances, yielding the stated variogram and $\Var(\overline{B}((k+r)\delta)) = \delta^\alpha((1-r)k^\alpha + r(k+1)^\alpha)$. Jensen's inequality for $x \mapsto x^\alpha$ (convex for $\alpha \ge 1$, concave for $\alpha \le 1$) and $|v-u| \le 1$ give the comparison.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bridge}]
\emph{(a)} By \eqref{eq:tilt-shift-invariance} and independence of $(\beta_k)$, tilting by $e^{X_\alpha(\delta)}$ gives $\EE[\max_{1\le k\le n} C_k] = \EE[\max_{0\le k<n} C_k]$, so $\EE[\max_{0\le k\le n} C_k] - \EE[\max_{0\le k<n} C_k] = \EE[(C_0 - \max_{1\le k\le n} C_k)_+]$; Ces\`aro averaging and dominated convergence give (a).

\emph{(b)} Lemma~\ref{lem:bridge-variogram} and Lemma~\ref{lem:slepian-exp} on $[0, n\delta]$ (dividing by $n\delta \to \infty$) compare $\cH_\alpha$ with $\overline{\cH}_\alpha^\delta$; $\cH_\alpha^\delta \le \overline{\cH}_\alpha^\delta$ is immediate. Moreover, $\sup_{k\ge 1} C_k \ge e^{X_\alpha(\delta)}$ gives $\delta\overline{\cH}_\alpha^\delta \le \EE[C_0] - 1 = \cH_1(\delta^\alpha) - 1$.

\emph{(c)} Setting $M_n \triangleq \max_{0\le k\le n} e^{X_\alpha(k\delta)}$, we have
\[
0 \le \max_{0\le k<n} C_k - M_n \le M_n\Bigl(\exp\bigl(\sqrt2\,\delta^{\alpha/2}\max_{0\le k<n}\beta_k^*\bigr) - 1\Bigr)
\]
with independent factors. Splitting $\{0, \dots, Kn\}$ into $K$ blocks of $n$ cells and tilting at each block's left endpoint yields \eqref{eq:bridge-gap}; with $x_n = \sqrt{\frac12\log n}$ and $n = \lceil 1/\delta\rceil$, the union bound on $\PP(\beta_k^* > x) = e^{-2x^2}$ gives $O(\delta^{\alpha/2}\sqrt{\log(1/\delta)})$.
\end{proof}

\subsection{Two-sided Monte Carlo bracketing for \texorpdfstring{$\alpha\in[1,2]$}{alpha in [1,2]}}

Putting $a_n \triangleq \EE[\max_{0\le k<n} e^{X_\alpha(k\delta)}]$ and $\overline{a}_n \triangleq \EE[\max_{0\le k<n} C_k]$, monotonicity of increments yields, for $\alpha \in [1, 2]$,
\begin{equation}\label{eq:simulation-bracket}
\frac{a_{2n} - a_n}{n\delta} - R_{n,\delta}(\alpha) \le \cH_\alpha \le \frac{\overline{a}_{2n} - \overline{a}_n}{n\delta},
\end{equation}
with no uncontrolled discretization or truncation error. Using Dieker--Yakir self-normalization \cite{DiekerYakir2014}, exact circulant embedding \cite{DaviesHarte1987} for lattice values, and exact conditional inversion $\PP(\log C_k > x \mid X_\alpha(k\delta) = y, X_\alpha((k+1)\delta) = y') = \exp(-\delta^{-\alpha}(x-y)(x-y'))$ ($x \ge \max(y, y')$) produces Table~\ref{tab:simulation} and Figure~\ref{fig:bridge} (for comparison only; not used in any proof).

\begin{table}[!ht]
\centering\small
\caption{Simulated two-sided brackets from \eqref{eq:simulation-bracket} ($R_{n,\delta}(\alpha) \le 10^{-4}$ subtracted on the left). For $\alpha < 1$, only the lower side applies. At $\alpha = 1$, $\cH_1 = 1$.}
\label{tab:simulation}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\alpha$ & $\delta$ & $n$ & Lower & s.e. & Upper & s.e. \\
\midrule
$0.7$ & $0.02$ & $24028$ & $0.8755$ & $0.0020$ & -- & -- \\
$0.8$ & $0.01$ & $22952$ & $0.9535$ & $0.0021$ & -- & -- \\
$0.9$ & $0.005$ & $26176$ & $0.9743$ & $0.0019$ & -- & -- \\
$1.0$ & $0.001$ & $89120$ & $0.9746$ & $0.0022$ & $1.0006$ & $0.0023$ \\
$1.05$ & $0.001$ & $72464$ & $0.9527$ & $0.0017$ & $0.9740$ & $0.0018$ \\
$1.1$ & $0.001$ & $58920$ & $0.9306$ & $0.0016$ & $0.9482$ & $0.0017$ \\
$1.2$ & $0.002$ & $19476$ & $0.8829$ & $0.0012$ & $0.9010$ & $0.0013$ \\
$1.3$ & $0.002$ & $14492$ & $0.8434$ & $0.0011$ & $0.8563$ & $0.0011$ \\
$1.4$ & $0.002$ & $11444$ & $0.8047$ & $0.0009$ & $0.8138$ & $0.0009$ \\
$1.5$ & $0.002$ & $9032$ & $0.7679$ & $0.0008$ & $0.7745$ & $0.0008$ \\
$1.6$ & $0.003$ & $4896$ & $0.7305$ & $0.0007$ & $0.7371$ & $0.0007$ \\
$1.7$ & $0.003$ & $4224$ & $0.6944$ & $0.0006$ & $0.6992$ & $0.0006$ \\
$1.8$ & $0.004$ & $2656$ & $0.6580$ & $0.0004$ & $0.6627$ & $0.0004$ \\
$1.9$ & $0.004$ & $2360$ & $0.6173$ & $0.0003$ & $0.6210$ & $0.0003$ \\
$1.95$ & $0.004$ & $2224$ & $0.5948$ & $0.0002$ & $0.5981$ & $0.0002$ \\
\bottomrule

\end{tabular}
\end{table}

\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{figures/bridge.pdf}
\caption{(a) Sample path of $\overline{X}_{\alpha,\delta}$ ($\alpha = 1.5$, $\delta = 1$). (b) Simulated lower (lattice) and upper (bridge interpolation) sides of \eqref{eq:simulation-bracket} versus $\delta$ for $\alpha = 1.5$ and $1.9$.}
\label{fig:bridge}
\end{figure}

\section{Further Bounds and Probabilistic Consequences}\label{sec:consequences}

\paragraph{Univariate lattice comparison.}
The upper bound below holds for every $\alpha\in\ocinterval02$ and $\delta>0$, since $\EE[\sup_{m\ge1}A_m]\ge\EE[A_1]$ in Proposition~\ref{prop:telescoping}. With $u \triangleq \delta^\alpha$ and $\alpha \in [1, 2]$, Proposition~\ref{prop:monotone} ($\Lambda(1, u) \le \Lambda(\alpha, u)$) and the exact discrete formula at $\alpha = 1$ \cite[Proposition~2.2]{BisewskiJasnovidov2025} yield
\begin{equation}\label{eq:lattice-bounds}
\frac{1}{\delta}\exp\!\left(-2\sum_{k=1}^{\infty}\frac{\bar\Phi(\sqrt{ku/2})}{k}\right)
\le \cH_\alpha^\delta \le \frac{2\Phi(\sqrt{u/2}) - 1}{\delta},
\end{equation}
where the tail omitted after $K$ terms is at most $p^{K+1}/(2(K+1)(1-p))$ ($p = e^{-u/4}$). As $\alpha\uparrow2$, the upper bound is attained up to an error $O\bigl(\varepsilon e^{-\delta^\alpha/(16\varepsilon)}\bigr)$, where $\varepsilon=2-\alpha$, for all $\delta\ge\sqrt\varepsilon$ \cite{PortierLog2026}.

\paragraph{Sharpened Airy expansion as $\alpha \uparrow 2$.}
\begin{proposition}\label{prop:airy-log-refinement}
With $A \triangleq \EE[\sup_{v\in\R}(\sqrt2 B_1(v) - v^2)] = 2^{1/3}\times 0.99619\ldots$ \cite[Eq.~(2.5)]{JansonLouchardMartinLof2010}, as $\varepsilon \downarrow 0$,
\begin{equation}\label{eq:airy-log-refinement}
\cH_{2-\varepsilon} \le \frac{1}{\sqrt\pi}\left[1 + \frac{\varepsilon}{4}\log\frac1\varepsilon + \left(\frac14 + \frac34\log\frac{4A}{3}\right)\varepsilon + o(\varepsilon)\right] \qquad \Bigl(\tfrac14 + \tfrac34\log\tfrac{4A}{3} \approx 0.636\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
Rescaling $u = \kappa^{-4/3} v$ ($s = \kappa^{-2/3}$) gives $\max(M_+(\kappa), M_-(\kappa)) \stackrel{d}{=} s Z_s$ with $Z_s = \sup_{v\in\R}(\sqrt2 B_1(v) - v^2 - s|v|) \uparrow Z_0$ as $s \downarrow 0$. Since $\PP(Z_0 > x) \le 2 e^{-4x^{3/2}/(3\sqrt3)}$, dominated convergence yields $F(\kappa) = 1 + A\kappa^{-2/3} + o(\kappa^{-2/3})$. Choosing $\gamma = C\sqrt\varepsilon$ in Theorem~\ref{thm:ub-main} gives $\sqrt\mu F(\kappa) = 1 + \frac\varepsilon4\log\frac1\varepsilon + (A C^{2/3} - \frac{1+\log C}{2})\varepsilon + o(\varepsilon)$, minimized at $C^{2/3} = 3/(4A)$.
\end{proof}

\paragraph{Transfers to classical Gaussian tails and Piterbarg constants.}
By \eqref{eq:tail}, every certified interval $[L, U]$ in Table~\ref{tab:known-values} encloses the asymptotic tail coefficient of $\PP(\sup_{[0, T]} G(t) > u)$ in $[L, U]\,T a^{1/\alpha} u^{2/\alpha}\bar\Phi(u)$ (and the corresponding stationary fluid-queue overflow prefactor \cite{HuslerPiterbarg1999, DebickiMandjes2011}) with certified multiplicative ratio $U/L \le 1.49$ across all tested exponents in $\oointerval{1}{2}$ ($1.002$ at $\alpha = 1.998$), versus $5$ to $19$ from prior proved bounds. Moreover, for Piterbarg constants $\mathcal{P}_\alpha^{b, I} \triangleq \EE[\sup_{t\in I} e^{X_\alpha(t) - b|t|^\alpha}]$ ($I = \cointerval{0}{\infty}$ with $d = 1$, or $I = \R$ with $d = 2$), any certified lower bound $L \le \cH_\alpha$ and any $\gamma > 0$ ($C \triangleq \sqrt{\mu/\pi}\,F(\kappa)$, $D \triangleq \EE[e^{M_+(\kappa)}] \le F(\kappa)$) yield
\begin{equation}\label{eq:piterbarg-transfer}
\sup_{T > 0} e^{-b T^\alpha}(1 + d T L) \le \mathcal{P}_\alpha^{b, I} \le D + d C\,b^{-1/\alpha}\Gamma(1 + 1/\alpha).
\end{equation}
The lower bound follows by restricting to $I \cap [-T, T]$ and using $\cH_\alpha(dT) \ge 1 + dT\cH_\alpha$; the upper bound follows by writing $e^{-b|t|^\alpha} = \int_{|t|}^\infty b\alpha s^{\alpha-1} e^{-b s^\alpha}\dd s$, interchanging supremum and integral, and applying \eqref{eq:ub-HT-Hdelta}.

\section*{Declarations}

\paragraph{Code and data availability.}
The manuscript source and all verification, certificate, and figure programs accompany the paper in the directory \texttt{verification} at\\
\url{https://github.com/AdrienPortier/pickands-explicit-bounds}.\\
Parameters are chosen numerically, then evaluated at fixed decimal inputs in outward-rounded ball arithmetic (except Theorem~\ref{thm:slope} for $1.05 \le \alpha \le 1.40$, controlled by Remark~\ref{rem:recursion}). Simulated values in Table~\ref{tab:known-values} come from \cite{DiekerYakir2014, Choi2015} and those in Table~\ref{tab:simulation} from \texttt{bridge\_mc.py}.

\paragraph{Funding.}
This work received no external funding.

\paragraph{Use of AI tools.}
Claude Opus~5.6 (Anthropic) assisted in the preparation of this work, including the proofs, the programs and the text. The author assumes responsibility for all content.

\end{document}